\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=23mm,top=22mm,bottom=24mm,footskip=12mm]{geometry}
\usepackage{microtype}
\AtBeginDocument{%
 \setlength{\abovedisplayskip}{7pt plus 3pt minus 3pt}%
 \setlength{\belowdisplayskip}{7pt plus 3pt minus 3pt}%
 \setlength{\abovedisplayshortskip}{3pt plus 2pt}%
 \setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}%
}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,decorations.markings}
\usepackage{xcolor,booktabs,array,tabularx,enumitem}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\conv}{conv}

\numberwithin{equation}{section}
\definecolor{sea}{RGB}{0,93,110}
\definecolor{rust}{RGB}{160,59,19}
\usepackage[colorlinks=true,allcolors=sea,pdfusetitle]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\allowdisplaybreaks[2]
\author{Mingchang Liu}
\date{}
\title{The cost of approximating a convex partition\\ by nearest neighbours}
\hypersetup{pdftitle={The cost of approximating a convex partition by nearest neighbours}}
\begin{document}
\maketitle
\begin{abstract}
How many labelled points suffice to reproduce a partition of the unit
cube into $q$ convex cells, up to volume error $\epsilon$?
In fixed dimension $d\ge2$ the worst minimum has order
$q^{(d+1)/2}\epsilon^{-(d-1)/2}$ for $1/q\le\epsilon\le\epsilon_d$.
The upper bound uses points with their true labels. The lower bound
already holds for binary power diagrams whose positive sets are unions
of disjoint coordinate boxes. Their worst cost stays of order $q^d$ from
error $1/q$ down to exact agreement off the frontier. We also give sharp bounds with
a prescribed distance margin and show how a shear can increase the cost.
\end{abstract}

\section{Introduction}

Consider a stack of thin slabs, coloured alternately black and white.
A line of sites perpendicular to the slabs can reproduce every change
of colour. Now put a second stack just above the first and turn its
stripes through a right angle. A site serving a large part of the
lower stack may then win points of both colours in the upper stack.
How much of the lower stack can one site still serve if a small
volume of errors is allowed?

We ask this question for an arbitrary partition of the unit cube
$Q=[0,1]^d$ into at most $q$ closed full-dimensional convex bodies with disjoint
interiors. Each body has a label. We ignore cell boundaries, a null set.
An ordinary nearest-neighbour rule assigns a label to each site in
a finite nonempty subset of $\mathbb R^d$. At a query $x$ write
$D_+(x)$ for the distance to the nearest site with the correct label,
and $D_-(x)$ for the distance to the nearest site of any other label.
An empty list has distance $+\infty$. For $\gamma\ge0$ we count as
errors the points where
\[
                      D_-(x)-D_+(x)\le\gamma .
\]
Thus the margin is a difference of Euclidean distances. At zero
margin the treatment of ties between distinct sites does not affect
the volume.

Let $N_d(q,\epsilon,\gamma)$ be the supremum over the partitions
of the minimum number of sites giving error volume at most
$\epsilon$, with value $+\infty$ if the requirement is impossible.
Throughout, $d\ge2$ is fixed, $q$ is a positive integer, and constants
in $\lesssim$, $\gtrsim$ and $\asymp$ may depend on $d$.
Set
\[
                t=\sqrt{\epsilon/q},\qquad w=t^2 .
\]

\begin{theorem}\label{thm:joint}
For $0<\epsilon<1/2$ and $0\le\gamma\le c_d w$,
\begin{equation}\label{eq:cost}
 N_d(q,\epsilon,\gamma)\ \lesssim\
          q\max\{1/t,\gamma/w^2\}^{d-1}.
\end{equation}
Each site can be placed inside a target body with its true label,
using $O_d(\log(2q/\epsilon))$ bits per coordinate. For large $q$ the bound is sharp up to a
constant factor on both ranges below.
\[
 \begin{array}{ll}
 1/q\le\epsilon\le\epsilon_d,&0\le\gamma\le c_dw,\\
 0<\epsilon<1/q,&t^3\le\gamma\le c_dw.
 \end{array}
\]
For all sufficiently large $q$, if $0<\epsilon\le\epsilon_d$ and
$\gamma>C_dw$, some partitions admit no finite solution.
\end{theorem}

For large $q$ and $0<\epsilon\le\epsilon_d$ the theorem leaves
the feasibility transition $c_dw<\gamma\le C_dw$ unresolved.
In the feasible range $\gamma\le c_dw$ the bounds for general
partitions need not match when both $q\epsilon$ and $\gamma/t^3$
tend to zero.

A \emph{power rule} selects the least of the scores
$|x-p_i|^2-\omega_i$ and returns its label. Equivalently it selects
the greatest affine function $2p_i\cdot x+\omega_i-|p_i|^2$.
For this correspondence see Aurenhammer~\cite{Aur}.
We call $p_i$ the generator. Unlike an ordinary site, a generator
can lie outside its own closed cell. We resolve identical scores by
a fixed priority and discard functions nowhere strictly greatest.
This preserves the upper envelope by continuity from generic points.
For each surviving function, interpolation towards a strict point
shows that its ambient closed cell is the closure of its strict cell.

All lower bounds in Theorem~\ref{thm:joint} use binary power rules
with at most $q$ scores. In the ambient space the closure of the positive class is a union of
at most $q$ pairwise disjoint bounded closed axis-parallel boxes.
Its boundary is the class frontier. Write $N_d^\square$ for this
restriction, measuring volume on $Q$ as before.

\begin{theorem}\label{thm:boxes}
For $q$ large, $0<\epsilon\le\epsilon_d$ and $0\le\gamma\le c_dw$,
\[
 N_d^\square(q,\epsilon,\gamma)\ \asymp\
     q\max\{\min(q,1/t),\gamma/w^2\}^{d-1}.
\]
At zero error and zero margin the order is $q^d$, even if the
upper bound is required to give the correct label at every
nearest site everywhere off the frontier in $\mathbb R^d$.
\end{theorem}

At zero margin this gives order $\Theta_{d,\epsilon}(q^{(d+1)/2})$
for fixed small positive error, and $\Theta(q^2/\epsilon)$ in dimension
three for $1/q\le\epsilon\le\epsilon_d$ (Figure~\ref{fig:cost}).
Below $1/q$ the cost for boxes levels off, but a common shear can
increase it (Theorem~\ref{thm:shear}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Latex]
\draw[->] (0,0)--(9.3,0) node[right]{$\log(1/\epsilon)$};
\draw[->] (0,0)--(0,4.05) node[above]{$\log N$};
\draw[gray,dotted] (0,2.3)--(4.55,2.3)--(4.55,0);
\draw[very thick,sea] (.8,.7)--(4.55,2.3)--(8.6,2.3);
\draw[thick,rust,dashed] (4.55,2.3)--(8.6,4.028);
\fill[sea] (4.55,2.3) circle(1.9pt);
\node[left] at (0,2.3) {$d\log q$};
\node[below] at (.8,0){$\log(1/\epsilon_d)$};
\node[below] at (4.55,0){$\log q$};
\node[rotate=23,above,sea] at (2.64,1.53){all partitions};
\node[below,sea] at (6.6,2.25){coordinate boxes};
\node[above,rust,rotate=23] at (6.55,3.22){general upper bound};
\end{tikzpicture}
\caption{Schematic comparison at zero margin, up to additive constants
on logarithmic axes.
The solid line gives the worst cost for boxes throughout, and for
general partitions up to $\log q$. To the right, the dashed line
continues the general volume estimate. The rising segments have
slope $(d-1)/2$.}
\label{fig:cost}
\end{figure}

\subsection{Earlier work}
Salzberg, Delcher, Heath and Kasif~\cite{Teacher,Salz} asked how many
examples a teacher knowing the target should give a nearest-neighbour
learner. For volume error on the cube they give $O(n^2/\epsilon)$ sites
for $n$ planar edges and state $O_d(n^d/\epsilon^{d-1})$ for $n$ faces
in higher dimensions~\cite[Corollaries 1.1--1.2]{Salz}. Planar partitions
have $O(q)$ edges after redundant subdivisions are removed. Even for
linear face counts in higher dimensions, \eqref{eq:cost} improves both
exponents at zero margin. For exact planar representation see
Bishop~\cite[Corollary~1.6]{B} for a bound in terms of vertices.

Salzberg et al.~\cite[Theorems 1--2 and Corollaries 2.1--2.2]{Salz}
obtain order $n^d$ for exact rectilinear examples by a product grid,
thin fingers attributed to Michael Goodrich, and additional layers.
We control the number of input scores and force this order even at
error $1/q$. The two opening theorems count all ordinary sites.
At zero margin the layered lower bound in Section~\ref{sec:layers}
holds even if we count only the active positive generators of a
competing power rule. Activity here means a strict win on positive
volume in the test region, whereas \cite[Appendix~D]{Comp} tests
activity in the whole space. The layer bound allows unrestricted
negative generators and up to $c_dq$
active positives outside their own closed cells. Theorem~\ref{thm:shear}
allows $c_dq/k$ such exceptions. For a binary site set with both labels present,
the signed gap $D_--D_+$ is twice the hypothesis margin of
Crammer et al.~\cite{LVQ}.

For one convex body, Dudley's outer approximation theorem~\cite{Dudley}
gives exponent $(d-1)/2$ in the reciprocal Hausdorff tolerance.
Reflecting an interior point across every facet plane realizes a
full-dimensional convex polytope as one Voronoi cell~\cite[Observation~2]{Salz}.
Pooling such lists lets sites compete across cells. To control this
competition, Section~\ref{sec:flow} places sites along curves shared by
adjacent cells and bounds the loss from changes of normal by the
total measure of the ridges. Other models include Poisson sampling
for a single body~\cite{HR} and queries allowing a multiplicatively
approximate nearest neighbour among given points~\cite{FM}.

\subsection{Outline}
In Section~\ref{sec:layers} a layer of width $h$ with stripes
of width comparable to $h^2$ confines typical winning heights
to this smaller scale. The other $d-1$ coordinates vary on the
scale $h$. Section~\ref{sec:shear} treats bounded densities and
shears. At zero margin the paired sites of Appendix~\ref{sec:pairs}
classify queries arbitrarily close to broad facets, if sites may be
relabelled. Theorem~\ref{thm:ball} forces
$\gtrsim q^{(d+1)/2}$ ordinary sites of each sign at fixed small
error even when the positive closure is a polyhedral ball.
Theorems~\ref{thm:grid} and~\ref{thm:denom} compare a common mesh
with separate denominators. Theorem~\ref{thm:algorithm} gives a
deterministic construction for rational inputs.

\section{Approximating the partition along common curves}\label{sec:flow}
A mesh of spacing $s$ along the boundary of each body costs
$O(qs^{1-d})$ points. We need to take $s$ as large as a constant
times $\sqrt{\epsilon/q}$. Throwing away the whole boundary strip of
width $s$ would cost order $qs$, far too much. We shall lose only
order $qs^2$ by following the facet normals through the strip.
The difficulty is to use the \emph{same} curves for nearby cells.
Otherwise, a site from a different cell can win a query even if
both cells have been sampled densely along their own normals.

\paragraph{The two scales.}
Suppose $0<4\rho\le s\le1$ and $q(s^2+\rho)$ is sufficiently
small in terms of $d$. We construct $O(qs^{1-d})$ sites
at depth at least $\rho/8$ in their own cells, with a
distance gap $\gtrsim\rho^2/s$ except on volume $O(qs^2+q\rho)$.
In this section $s$ denotes the spacing, $\ell$ denotes arclength,
and $t=\sqrt{\epsilon/q}$. Taking $\rho$ of order $w=t^2$ allows
$s$ of order $t$ under the volume bound, giving a gap of order
$w^2/t=t^3$. For larger margins we decrease $s$ to order $w^2/\gamma$.
We first group nearly parallel facets, controlling the loss when
neighbours fall into different groups. In each group we construct
curves following the normals and sample their first and last
contacts with suitable patches. A descent along these curves
excludes a closer sample of the wrong label.

\subsection{How often do the normals change?}
Each cell is a polytope. Separate its open interior from the interior
of every other cell, using one hyperplane for each pair. The intersection
of the corresponding closed halfspaces with $Q$ contains the cell and
has interior disjoint from the other open cells. Density and closure
give equality. Use each body's own facets, without subdividing them
along the facets of other bodies. For such a facet $F$ put
\[
        p_F=\mathcal H^{d-2}(\partial_{\rm rel}F),\qquad
        D_F(y)=\operatorname{dist}(y,\partial_{\rm rel}F)\quad(y\in F).
\]
We have
\begin{equation}
     \sum_F p_F\le C_d q,\quad
     \mathcal H^{d-1}\{y\in F:D_F(y)\le r\}\le C_d r p_F.                    \label{eq:flow2}
\end{equation}
The first estimate in \eqref{eq:flow2} follows by taking planar sections.
In the plane split edges at meetings and suppress redundant straight
vertices. Every vertex except possibly a corner of the square has
degree at least three. Euler's formula bounds the total number of
edge ends, and hence the sum of the numbers of corners of the cells,
by $O(q)$. In higher dimensions project each ridge of each body
onto a coordinate $(d-2)$-plane with Jacobian at least
$\binom d2^{-1/2}$. Such a projection exists by the sum of the
squares of the minors of an orthonormal frame. Over almost every
point of the image the complementary coordinate two-plane cuts
the two incident facets transversely in a corner. Integrate the
planar count in each of the finitely many directions. Each ridge
belongs to two facets of its body.

For the second estimate take a nearest supporting hyperplane of the
relative boundary and a coordinate direction within the facet with
normal component of magnitude at least $1/\sqrt{d-1}$. The point
lies within $\sqrt{d-1}\,r$ of the end of the corresponding fibre.
The fibre bases are covered by the projection of the relative
boundary. Summing over the signed directions proves the claim.
The same argument in dimension $d$ bounds the inner strip of width
$r$ of any cell by $C_dr$, since the projections lie in a bounded
set.

In the sum a shared facet of two bodies can occur twice. Two facets whose relative
interiors meet have parallel normals. Otherwise even the two inner open
half-neighbourhoods would meet for distinct bodies.

Fix \(L>1000\sqrt d\). Partition the unoriented normal lines into boundedly many
sectors of angular radius below .01 about a representative in each nonempty
sector. We claim that the sectors can be chosen so that
$|\mathcal E\cap Q|\lesssim qs^2$, where we set
$F_L=\{y\in F:D_F(y)\ge Ls\}$ and
\[
   \mathcal E=\{x:B(x,10s)\text{ meets two trimmed facets }F_L,G_L
   \text{ in different sectors}\}.
\]
The balls are open, so $\mathcal E$ is open.

Represent lines by orthogonal rank-one projectors and partition their entries by
fixed small mesh with independent uniform shifts. Taking the mesh small enough
gives the required angular radius. Call a facet a witness at $x$ if its trimmed part meets $B(x,10s)$.
The probability of splitting the witnesses among sectors is
bounded by \(C_d\) times the diameter of the witnessing projectors, by summing
over the coordinate ranges of this finite set. Take diameter zero if there are
fewer than two witnesses.

All witnesses at $x$ admit one common height coordinate $i$ with
\(|u_i|\ge1/(2\sqrt d)\) for all their unit normals $u$. In fact if two disks of
radii \(R_1,R_2\) belong to facets with centres \(y_1,y_2\), then
\begin{equation}
              \sin\angle(u_1,u_2)\le
                        2|y_1-y_2|/\min(R_1,R_2).                           \label{eq:flow3}
\end{equation}
Otherwise project the second normal into the first disk plane and correct \(y_1\)
along that direction by less than half the lesser radius to reach the second
plane. This gives a common relative interior point, impossible for nonparallel
planes. Apply this with radii \(Ls\) and centres at distance below \(20s\), taking
$i$ a largest component of the first normal. In this chart each witnessing facet
graph over the coordinates \(X=x_{\hat i}\) is defined on an open neighbourhood of
$X$ in its projected domain, with $|h_F(X)-x_i|\le 20\sqrt d\,s$.
Indeed moving from its centre to this point on the graph costs at most \(20\sqrt d\,s<Ls\).

Fix $i$ and list all facets with \(|u_i|\ge1/(2\sqrt d)\) in order of their
heights over $X$, using those whose projected relative interiors contain $X$.
Heights are affine functions on open convex domains. Break ties of identical
functions by a fixed order. Their list cannot exchange positions on an overlap
since different slopes at a common point are impossible. The projectors are
Lipschitz functions of the gradients of these affine heights. For the witnesses in
this chart their diameter is bounded by a constant times
\[
            \sum_{F,G\ {\rm consecutive}}\ 
                  |\nabla h_F-\nabla h_G|\,
                  {\bf1}_{\{|h_F-x_i|,|h_G-x_i|\le 20\sqrt d\,s\}} .
\]
Indeed the whole list between the first and last witnesses is in this height
range. Use the sum over all charts for a bound valid at every $x$.

Integrating in \(x_i\) gives a factor \(C_ds\) and restricts the consecutive pairs
to gaps \(0\le h_G-h_F\le C_ds\). Bound the gradient norm by the sum of absolute
partial derivatives. For any other coordinate $j$, fix all base coordinates except
\(x_j\). Each active domain cuts this line in an interval. As \(x_j\) increases,
insertions and deletions happen only at domain endpoints. An insertion or deletion
changes at most three adjacency pairs, so with $n$ nonempty intervals there are
\(O(n)\) runs of consecutive pairs, counting each pair for as long as its
adjacency persists. Simultaneous changes may be processed one at a time without
counting intervals of length zero. On each run the affine gap gives
\[
          \int {\bf1}_{0\le h_G-h_F\le C_ds}\,
                    |\partial_j(h_G-h_F)|\,dx_j\le C_ds .
\]
The integral of $n$ over the remaining coordinates is at most \(\sum_F p_F\),
since the projection of $F$ onto the remaining \((d-2)\)-plane is covered by the
projection of its relative boundary. For \(d=2\) each nonempty interval simply
contributes one. By \eqref{eq:flow2} the expected volume of \(\mathcal E\) is
\(O_d(qs^2)\). Fix such a choice of sectors.

\subsection{Which queries to retain}
Let \(\delta(x)\) denote distance to the union of all cell boundaries, including
the cube boundary. Ignore these null boundaries themselves. For \(\delta(x)\le
s\), choose a closest facet $F$ of the containing body $K$ with inward unit normal
$u$. The closest point \(y=x-\delta(x)u\) belongs to $F$ since the closed
\(\delta(x)\)-ball about $x$ lies in $K$. Use unit-normal facet inequalities to
see this for each minimizing inequality.

Suppose a curve passes within $s$ of $x$ at normal offset $h$.
We want its angular error from the facet normal to be at most a
small multiple of $(|h|+\delta(x))/s$. Then the transverse drift
cannot undo the decrease in squared distance as we approach the
patch around $x$. The exponential cutoff below supplies this accuracy
and has a finite integral in the direction away from a ridge.

Keep the triples \((K,F,x)\) with
\(x\notin\mathcal E\) satisfying
\begin{equation}
                  \rho\le\delta(x)\le s,\qquad
                  \delta(x)\ge Ms\exp(-D_F(y)/(Ms)),                         \label{eq:flow4}
\end{equation}
where $M$ is a sufficiently large constant independent of $s$. Keep all $x$ of
depth above $s$ outside the exceptional set, and at lower depths retain any $x$
with at least one such triple. Ties may supply several triples. The triples form a
compact set, since the right side in \eqref{eq:flow4} has a positive lower bound
for fixed $s$. Excluding depths below $\rho$ costs $O(q\rho)$ by the inner strip
estimate. Using facet-foot coordinates and then \eqref{eq:flow2}, the additional
rejected volume is at most
\begin{equation}
  \sum_F \int_F Ms\,e^{-D_F(y)/(Ms)}\,dy
   =\sum_F\int_0^\infty e^{-r/(Ms)}
                       \mathcal H^{d-1}\{D_F(y)\le r\}\,dr
   \le C_dM^2 q s^2.                                                        \label{eq:flow5}
\end{equation}
In particular \(D_F(y)\ge Ms\log M\) on every triple. Require $M\log M>\max\{L,100\}$.

The cylinder centred at $x$ of half-height \(a_x=\delta(x)/4\) along $u$ and
transverse radius \(D_F(y)/4\) lies in \(\operatorname{int}K\). Indeed cone the
facet disk from $y$ to \(x+\delta(x)u\in K\), using convexity. The cone has radius
at least \(3D_F(y)/8\) at the indicated heights.

\subsection{A smooth choice of normal}

Work independently in each sector having triples. Use all facets in that sector as
sources and orient their unit normals \(u_F\) within .01 radians of one fixed
direction $n$ there. This orientation need not agree with the inward one. For any
$p$ put \(l_F(p)\) equal to its signed distance to the facet plane along this
normal, and \(D_F(p)\) equal to the relative depth of its perpendicular foot,
extended by zero outside the facet. Both are 1-Lipschitz. Set
\begin{equation}
               \alpha(p)=\min\bigg(1,\min_F\left\{
                 \frac{|l_F(p)|}{Ms}+\exp(-D_F(p)/(Ms))\right\}\bigg).        \label{eq:flow6}
\end{equation}
This positive function has an input-dependent positive lower bound, compact
sublevels below 1, and Lipschitz constant \(2/(Ms)\). A minimizing facet at small
\(\alpha\) supplies a radius at least \(Ms\log(1/\alpha)\) through its foot and
satisfies \(|l_F|\le Ms\alpha\).

For every $p$ with \(\alpha(p)\le a_*=e^{-8}\), write \(u_p\) for any
corresponding minimizing unit normal. Define
\[
         B_p(r)=\{z:|z-p|\le rs,\quad
                          |(z-p)\cdot u_p|\le rs\alpha(p)\}.
\]
For all sufficiently small fixed \(r_0>0\), \(0<r\le r_0\), and \(z\in B_p(r)\), we have
\begin{equation}
             (1-Cr)\alpha(p)\le\alpha(z)\le (1+Cr)\alpha(p),\qquad
                            |u_z-u_p|\le C\alpha(p).                        \label{eq:flow7}
\end{equation}
Here \(u_z\) is any minimizing normal even if \(\alpha(z)\) slightly exceeds
\(a_*\). The minimizing source at $p$ proves the upper bound since its exponential
term grows by a factor at most \(e^{r/M}\). Through $z$'s two feet on the source
planes for $p$ and $z$ the disk radii are at least \(5Ms\), and their centres are
separated by \(O(Ms\alpha(p))\). Thus \eqref{eq:flow3} proves the normal estimate,
using the consistent orientations. Now \(|(z-p)\cdot u_z|\le (1+C)rs\alpha(p)\),
so reversing the exponential comparison gives the lower bound as well. These
constants are independent of \(M\ge1\).

Construct a smooth oriented unit vector field $e$ on \(\{\alpha<a_*\}\) with
\begin{equation}
          |e(p)-u_p|\le C\alpha(p),\qquad
          |De(p)|\le C/s,\qquad
          |De(p)v|\le C\alpha(p)|v|/s\quad (v\perp e(p)).                   \label{eq:flow8}
\end{equation}
It lies within angle .01 of $n$. Here are details to ensure independence of the
minimum tolerance. If two boxes \(B_p(r), B_z(r)\) meet, \eqref{eq:flow7} at the
common point gives comparable \(\alpha\)'s and \(|u_p-u_z|\le C\alpha(p)\). Hence
\(B_z(r)\subset B_p(E r)\) for a fixed $E$ by the two defining inequalities. Choose
\(\lambda>0\) so small that \(2E\lambda\ll r_0\). Take a maximal disjoint
collection \(B_{p_i}(\lambda)\) of centres at \(\alpha\le a_*\), finite by
compactness and the input-dependent positive minimum. The boxes
\(B_{p_i}(E\lambda)\) cover these centres and all points of that sublevel by
maximality. The boxes \(B_{p_i}(2E\lambda)\) have uniformly bounded overlap by
volume comparison. Indeed all boxes at any common point have comparable thickness
and their disjoint smaller boxes fit in one \(B_{p_j}(2E^2\lambda)\), whose volume
is at most a fixed multiple of each smaller volume.

Choose smooth nonnegative bumps on the larger boxes equal to 1 on the middle
boxes, using fixed smooth cutoffs in the scaled squared length and scaled normal
coordinate. In direction $v$ their derivative is bounded by
\[
                      \frac{C}{s}
                      \left(|v|+\frac{|v\cdot u_{p_i}|}{\alpha(p_i)}\right).
\]
Take the unit normalization of the sum of bump-weighted \(u_{p_i}\). Its
denominator is at least .99 and all these normals are within \(C\alpha(p)\) of
\(u_p\) by \eqref{eq:flow7}. Differentiating the normalization projects every
differentiated summand onto \(e(p)^\perp\), gaining a factor \(C\alpha(p)\). If
\(v\perp e(p)\) its dot product with each contributing normal is also at most
\(C\alpha(p)|v|\). This proves \eqref{eq:flow8}.

For \(\alpha(p)<a_*/2\) and \(v\perp e(p)\) with \(|v|\le\delta s\), \(\delta\) a
sufficiently small dimensional constant, we shall use
\begin{equation}
    \alpha(p+v)/\alpha(p)=1+O(\delta),\qquad
    |e(p+v)-e(p)|\le C\alpha(p)|v|/s.                                       \label{eq:flow9}
\end{equation}
The first follows from \eqref{eq:flow7} since \(p+v\in B_p((1+C)\delta)\). Along
the entire segment \eqref{eq:flow7} and \eqref{eq:flow8} give \(|e(p+\tau
v)-e(p)|\le C\alpha(p)\). Decomposing $v$ there into its new longitudinal and
transverse components and using both derivatives in \eqref{eq:flow8} proves the
second bound by integration.

\subsection{A finite family of curves}

Normal trajectories may turn rapidly along their length. We control
instead how far two nearby trajectories drift apart. This requires
measuring their separation perpendicular to one of them. The transverse separation can grow at a rate
proportional to $\alpha/s$ times its size. Integrating this coefficient
will give a time parameter that controls distortion on long arcs.

\begin{lemma}\label{lem:graph}
For sufficiently small fixed $a>0$ there is a finite graph of arcs
in this sector within $s/100$ of every point where $\alpha\le a/10$.
Its tangents make angle at most $C\alpha$ with the line spanned by
$e$ at their position. Where $\alpha<a/3$ one can continue along
the graph in either sense of projection on $n$. The arcs split at
all attachments into pieces of length at most $s/100$ with only
$O_d(1)$ pieces meeting any $s$-ball. Incidental crossings require
no change of arc.
\end{lemma}

\begin{proof}
Use arclength $\ell$ along integral curves of $e$, with auxiliary clock
\[
                      T(\ell)=s^{-1}\int_0^\ell\alpha(\xi(v))\,dv .
\]
We have \(|d\alpha^2/dT|\le4/M\le4\) almost everywhere by \eqref{eq:flow6}. Choose \(0<a<a_*/20\), then
\(\beta>0\) sufficiently small compared with \(a^2\) and the preceding dimensional
bounds, then \(0<\eta\ll\beta\). Over $20\beta$ of clock time
$\alpha^2$ changes by at most $80\beta<a^2/4$. Hence an arc starting
at $\alpha\le2a$ stays below $3a$, and one starting at $\alpha<a/2$
stays below $a$. The relevant sublevel is compact and $\alpha$ has a
positive minimum, so the arc exists throughout $[-20\beta,20\beta]$.
It projects on $n$ with speed at least $.99$. Also, since $\alpha\le1$,
an interval of clock length $u$ requires arclength at least $su$.

\paragraph{Comparison.}
The same estimate will serve for the polygonal construction in
Appendix~\ref{sec:algorithm}. Allow two unit-speed, piecewise $C^1$
arcs $\xi,\zeta$ whose positive tangents differ from $e$ by at
most $\kappa\alpha$, $0\le\kappa\ll\eta$. Here $\kappa=0$.
Start at $\alpha\le2a$ with separation at most $\nu s$,
$\eta\le\nu\le100\eta$, and match the arcs in transverse planes
as in Figure~\ref{fig:transport}. With $E=e(\xi)$ require
\[
               v=\zeta(\sigma(\ell))-\xi(\ell)\perp E(\ell).
\]
The initial shift costs at most $2\nu s$ of arclength by projection,
and is zero for points already matched. While $|v|\le5\nu s$,
differentiation and \eqref{eq:flow8}--\eqref{eq:flow9} give
\begin{equation}\label{eq:flow10}
 \sigma'=\frac{\xi'\cdot E-v\cdot E'}{\zeta'(\sigma)\cdot E},
 \qquad |\sigma'-1|\lesssim |v|/s+\kappa,\qquad
 |\Pi_{E^\perp}v'|\lesssim\alpha(\xi)(|v|/s+\kappa).
\end{equation}
Indeed $|E'|\lesssim1/s$, and the fields at matched points differ
by $O(\alpha(\xi)|v|/s)$. Both numerator and denominator stay
positive and bounded away from zero. Thus the match is locally
Lipschitz even at a corner, and the one-sided bounds integrate
across it.
Even when $\sigma'-1$ is large compared to $\alpha$, its
longitudinal contribution disappears on projection.

Transport a normal basis by $w'=-E(w\cdot E')$. This preserves
orthonormality and perpendicularity to $E$, and the resulting
isometry $P$ satisfies $|(P^{-1}v)'|=|\Pi_{E^\perp}v'|$ by
differentiating the components in this basis.
Integrating in clock time and applying Gronwall's inequality gives
\begin{equation}\label{eq:flow11}
 |P^{-1}v-v(0)|\le (|v(0)|+\kappa s)(e^{C_1|\Delta T|}-1).
\end{equation}
Since $|v(0)|\le3\nu s$, this keeps $|v|\le4\nu s$ for
$|\Delta T|\le6\beta$. The clocks advance within a factor two
by \eqref{eq:flow9}--\eqref{eq:flow10}. Including the initial shift,
the matched portion thus fits inside the $20\beta$ window,
which justifies continuation throughout.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Latex]
\draw[very thick,sea] (0,.55) .. controls (1.3,.55) and (2.1,0) .. (4,0)
 .. controls (5.8,0) and (6.6,.6) .. (8.2,.6) node[right] {$\xi$};
\draw[thick] (0,1.8) .. controls (1.4,1.8) and (2.3,1.24) .. (4,1.24)
 .. controls (5.7,1.24) and (6.9,2) .. (8.2,2) node[right] {$\zeta$};
\draw[gray,densely dashed] (4,-.4)--(4,1.94);
\draw[->,sea,thick] (4,0)--(5.5,0) node[below] {$\xi'(\ell)$};
\draw[->,rust,very thick] (4,0)--node[left] {$v(\ell)$}(4,1.24);
\draw (4.15,0)--(4.15,.15)--(4,.15);
\fill (4,0) circle (1.65pt) node[below left] {$\xi(\ell)$};
\fill (4,1.24) circle (1.65pt) node[above right] {$\zeta(\sigma(\ell))$};
\end{tikzpicture}
\caption{For integral curves the second point is chosen in the normal plane of the first
curve. The derivative of the displacement in a transported basis
depends only on its transverse variation. The separation is exaggerated.}
\label{fig:transport}
\end{figure}

\paragraph{Cover and connections.} Set \(b=\beta/20\). Take a maximal disjoint
collection of closed \(\eta s\)-tubes about the integral segments of clock times
\([-b,b]\) through centres with \(\alpha\le a\), finite by packing centre balls in
a compact set. For each retained centre install its main arc on
\([-\beta,\beta]\). Every possible centre $y$ has some point $z$ of a main arc, at
its absolute clock at most \(4b\), satisfying
\begin{equation}
                              |z-y|\le8\eta s,\qquad z-y\perp e(y).         \label{eq:flow12}
\end{equation}
This is direct for retained centres. For a discarded centre two short segments
have points within \(2\eta s\). Compare from there to $y$ along the discarded
segment as first trajectory. The second uses at most \(4\eta+2b\) in addition to
its initial clock reading of magnitude at most $b$. The comparison proves
\eqref{eq:flow12}.

At each main endpoint with \(\alpha<a/2\), extend its integral trajectory outward
a further positive clock length \(\beta\) to $y$, taking \(\xi\) on the extension
outward with either required sign. Since
$\alpha(y)^2\le a^2/4+4\beta<a^2$, the point $y$ is eligible for
the cover. Take $z$ as in \eqref{eq:flow12}, and transport
\(z-y\) backwards along this extension by the normal-plane transport above to give
\(w(\ell)\). Use the connector
\[
                            \xi(\ell)+(T(\ell)/\beta)w(\ell),
\]
with clock starting anew at zero. Its derivative is
\[
                  \big(1-(T/\beta)w\cdot\xi''\big)\xi'
                                      +\frac{\alpha(\xi)}{\beta s}w .
\]
The first coefficient differs from 1 by \(O(\eta)\) by \eqref{eq:flow8}, and the
second vector has norm at most \((8\eta/\beta)\alpha(\xi)\). In particular every
connector is regular and projects onto $n$ with speed of absolute value above .9.
Its displacement from \(\xi\) is perpendicular to $e$ there, so \eqref{eq:flow9}
gives its tangent error \(O(\alpha)\) at its actual position. It joins the main
endpoint in the required sense to the interior of a main arc. Hence at every
endpoint with \(\alpha<a/3\) a path can continue forward or backward as needed,
with preserved sign of projection onto $n$.

\paragraph{Multiplicity.} Fix $x$. Every retained centre \(p_i\) with an installed
arc meeting \(B(x,\eta s)\) has its extended integral segment of clock times
\([-2\beta,2\beta]\) approaching $x$ to within \(9\eta s\). Here \(\alpha<1.5a\)
on each such extension by smallness of \(\beta\), and \(\alpha(x)<2a\) by the
absolute Lipschitz bound. Compare from that approach point back to \(p_i\), taking
as second arc the common reference integral through $x$. This yields a reference
point of absolute clock at most \(4\beta+18\eta\) within \(36\eta s\) of \(p_i\).

Choose \(z_i\) nearest to \(p_i\) on the reference restricted to clock times
\([-5\beta,5\beta]\). It is interior. Indeed the previous point has physical
arclength at least \(\beta s/2\) from either endpoint. Thus its
projection on $n$ differs from each endpoint projection by at least
$.99\beta s/2>72\eta s$, whereas its distance to $p_i$ is at most $36\eta s$.
It follows that \(p_i-z_i\perp e(z_i)\)
and \(|p_i-z_i|\le36\eta s\). Use one transported orthonormal basis along the
entire reference.

Bin the signed clocks of the \(z_i\) into intervals of length \(b/10\) and the
components of \(p_i-z_i\) in the transported basis into sets of diameter \(\eta
s/4\). Only boundedly many pairs of bins occur. No two retained centres can share
a pair. Indeed follow the reference as first trajectory from \(z_i\) to \(z_j\),
matched to the arc starting at \(p_i\) as second. No initial shift is required.
The latter clock changes by at most \(b/5\), and its displacement components in
that same transported basis change by at most
\[
                       36\eta s(e^{C_1 b/10}-1)<\eta s/4
\]
by \eqref{eq:flow11} and the choice of \(\beta\). The second trajectory ends
within \(\eta s/2\) of \(p_j\), contradicting disjointness of the short tubes.

Thus multiplicity of installed arcs in an \(\eta s\)-ball is bounded, and hence in
a \(2s\)-ball by a bounded cover. The length of each incident arc within the
latter ball is \(O(s)\) by monotonicity with a lower speed bound, even for
disconnected intersection. Divide arcs into pieces of lengths between \(s/200\)
and \(s/100\), or one piece when shorter. Further split each chosen main arc at
its chosen connector attachments. Each such split is charged to an incident
connector. Only \(O_d(1)\) pieces therefore meet any $s$-ball. The finite attachment
list and regular strictly monotone pieces ensure there is no accumulation of
transitions in finite arclength, after omitting zero lengths. Incidental crossings
do not require switching between arcs. \end{proof}

\subsection{Accuracy near a facet}

All constants in the curve construction can be fixed before $M$.
Indeed \eqref{eq:flow7} compares a separation $O(Ms\alpha)$
with radii at least $5Ms$. Thus $r_0$, the enlargement factor $E$
and the cutoff scale $\lambda$ in the covering can be chosen
uniformly for $M\ge1$. The overlap estimate compares volumes
with the same factor $\alpha$ up to a bounded ratio. Hence
\eqref{eq:flow8}--\eqref{eq:flow9} are uniform too. The clock
uses only $|d\alpha^2/dT|\le 4/M$, and the comparison, connector
and packing bounds then allow the same $a,\beta,\eta$ for every
$M$. The minimum of $\alpha$ enters only to ensure finiteness.
Fix $M$ once for all the clearance, angle and descent estimates
below, before choosing $s$ and constructing the curves.

For a triple \((K,F,x)\) in this sector write \(\delta=\delta(x)\), $y$ its foot,
and \(h=(p-x)\cdot u_F\). For \(|p-x|\le4s\) equation \eqref{eq:flow4} gives
\[
  \alpha(p)\le\frac{|l_F(p)|}{Ms}+e^{-D_F(p)/(Ms)}
            \le C\frac{|h|+\delta}{Ms}=:B .
\]
The exponential changes by a factor at most $e^{4/M}$.
Thus $B\le 5C/M<a/10$ by our choice of $M$.
Comparing the minimizing normal at $p$ with \(u_F\) uses \eqref{eq:flow3} at $p$'s
two feet, with separation \(O(Ms B)\) and radii at least \(Ms\). Therefore any
unit tangent $w$ of this sector's graph there satisfies
\begin{equation}
                       \sin\angle(w,u_F)\le
                                    C_d\frac{|h|+\delta}{Ms}.              \label{eq:flow13}
\end{equation}
This uses \eqref{eq:flow8} and the graph tangent guarantee. Our choice of $M$
makes this sine smaller than $.01$.

\subsection{Sampling at the first and last contacts}

First take, separately in each body, internal maximal \(r/4\)-separated nets on
each range \(r\le\delta(x)<2r\) meeting the cube, for dyadic
\(r=s/2,s,2s,\ldots\). The $r$-neighbourhood of each body boundary has volume
\(O_d(r)\) at these bounded radii. For its inner layer use the signed coordinate
fibre argument of \eqref{eq:flow2}. For its outer layer add the coordinate
intervals of radius $r$ successively, each increment bounded by twice $r$ times a
bounded projection measure. Packing the separated nets and summing the geometric
series gives \(O_d(qs^{1-d})\) sites, and every query with \(\delta\ge s/2\)
already has a site strictly nearer than its boundary.

For each $K$ and each sector form the compact union \(P_K\) over triples of $K$ in this sector of the patches
\[
       x+\{v:|v\cdot u_F|\le\delta(x)/32,\
                                  |\Pi_{u_F^\perp}v|\le2s\}.
\]
The sector index on \(P_K\) is suppressed. By the cylinder estimate every patch is
in \(\operatorname{int}K\), and through each point of it a disk of radius $s$
normal to \(u_F\) lies inside \(\operatorname{int}K\). On each graph piece of this
sector meeting \(P_K\), sample the first and last points of the piece in \(P_K\)
in parameter order. Since this union lies within \(4s\) of the boundary of $K$,
its meeting pieces cost only \(O_d(s^{1-d})\) samples per body per sector. Indeed
cover the strip by that many $s$-balls using the enlarged strip volume and apply the
graph multiplicity bound. All samples are in the cube though the arcs need not be.
Merge duplicates and label every site correctly in its open body.

Consider a retained $x$ with \(\delta=\delta(x)<s/2\), belonging to a triple of
$K$ with facet $F$ and normal \(u_F\). From a graph point $p$ of its sector within
\(s/25\) of $x$ outside \(P_K\), one has \(|h|>\delta/32\). Follow the graph in
the sense decreasing \(|h|\). In the $s$-ball about $x$ the graph permits
continuation at each chosen junction, with the same signed scalar derivative, of
magnitude above .99, by the sector and \eqref{eq:flow13}. Until reaching
\(|h|=\delta/32\), the half derivative in arclength of squared distance to $x$ is
bounded above by
\begin{equation}
                    -.99|h|+C_d\frac{|h|+\delta}{M}\le-c\delta                      \label{eq:flow14}
\end{equation}
by the same choice of $M$, since $|h|+\delta\le33|h|$.
Thus the distance decreases, validating the $s$-ball
condition. At the threshold the point lies in the patch for $x$. A first meeting
with \(P_K\) therefore occurs strictly closer to $x$ than $p$.

By graph coverage there is some graph point of this sector within \(s/100\) of
$x$. It already belongs to \(P_K\) or the preceding argument gives a meeting
equally close. The piece length and sampling thus supply a site within \(s/50\) of
$x$. Take any site $p$ of another body within $s/25$ of $x$. It cannot be an
interior-net point, since its own boundary depth would be at least \(s/2\). Hence
$p$ is a graph sample. It must be from the \emph{same} sector. In fact its
supplying patch has a trimmed facet foot within \(4s\) of $p$ by \eqref{eq:flow4},
while $y$ is within $s$ of $x$. Two different sectors would put $x$ in \(\mathcal
E\). Thus \eqref{eq:flow14} applies to this wrong $p$ and supplies a first meeting
$z$ with \(P_K\) strictly closer than $p$.

Take the piece incoming at $z$. If the path entered that piece at its endpoint,
$z$ is first or last contact on the whole piece and was sampled. The only other
possibility of a missed contact is when the path began partway through the piece
at $p$ with a preceding visit \(z'\) to \(P_K\) on that piece. Here splitting at
all chosen connector attachments was used.

Take a triple supplying $z$ with normal \(u_*\). The whole piece lies within
\(4s\) of that triple's centre and projects monotonically on \(u_*\) with absolute
speed at least .99 by \eqref{eq:flow13}. The ray from \(z'\) through $p$ reaches
the hyperplane through $z$ normal to \(u_*\) strictly beyond $p$, at distance at
most \(2s/100\) from \(z'\) by the chord's projected speed. Hence it meets the
disk of radius $s$ through $z$ inside \(\operatorname{int}K\). By
\(z'\in\operatorname{int}K\) and convexity this puts $p$ in
\(\operatorname{int}K\), impossible. Consequently $z$ was sampled strictly closer
than $p$.

\subsection{The gap after rounding}
For every point in a patch, the cylinder used above still contains
a ball of radius $\rho/8$ about that point. This holds because
$\delta\ge\rho$, the axial offset is at most $\delta/32$ and the
transverse radius of the cylinder is at least $25s$. Hence a site
in a different body travels at least $\rho/8$ before the first
meeting. By \eqref{eq:flow14} the squared distance decreases by at
least $c\rho^2$. Dividing by the sum of the distances gives a gain
of at least $c'\rho^2/s$. A site farther than $s/25$ loses by
at least $s/50$. At a query of depth $\delta\ge s/2$ the net gives a
gap at least $3\delta/4$, since every site in another body is at
distance at least $\delta$. We can now merge the labels of any
bodies of the same colour. The gap can only increase.

The volume we lost was at most $C_d(qs^2+q\rho)$.
Take $\rho=c_0w$ and
\[
       s=\min\{c_1t,c_2\rho^2/(4\gamma)\},
\]
omitting the second term at zero margin. Choose $c_1$ small, then
$c_0$ small enough for the volume bound and $4\rho\le c_1t$.
Take $c_2$ no larger than the gap constant, and restrict
$\gamma\le c_dw$ with $c_d$ small enough to ensure $s\ge4\rho$.
We obtain a gap of at least $4\gamma$ and at least a constant times
$t^3$. All sites are at distance at least $\rho/8$ from their cell
boundaries. Rounding to a common dyadic grid of spacing a sufficiently
small constant times $\max(t^3,\gamma)$ therefore preserves the true
labels and leaves a strict gap above $\gamma$. Each distance changes
by at most the rounding displacement. The count $O(qs^{1-d})$
now gives \eqref{eq:cost}.

\section{Thin layers}\label{sec:layers}
A thin layer limits the height of a winning site. Two translates
of a query in each transverse layer then limit its other coordinates.
For power competitors measure disagreement with the winning label at
zero margin. After merging identical scores by priority, ties are null.
A generator is \emph{active} if it wins strictly on positive Lebesgue
volume in the test region, even if the sampling law gives the cell zero mass. It is
\emph{misplaced} if outside its ambient closed power cell.

We recall the construction of \cite[Lemma~7.3]{Comp} and include the proof.

\begin{lemma}[Facet companions]\label{lem:facets}
Suppose each of finitely many pairwise disjoint full-dimensional
compact convex polytopes has an affine score strictly above all
the others on that polytope. One extra score per facet of each
polytope realizes them as closed positive power cells.
\end{lemma}
\begin{proof}
For a polytope with score $L$ and facet inequality $f\le0$, add a negative
score $L+\lambda f$. Choose $\lambda>0$ small enough to preserve
strict loss on the other polytopes, by compactness. Inside the polytope
$L$ wins, and outside it some companion beats $L$.
For polynomially many rational facets and scores with $O(\log m)$
bits per coefficient, gaps at vertices are at least inverse
polynomial and violations at most polynomial, by fixed-size
determinants. Thus inverse-polynomial multipliers suffice. A rational
grid with more choices than scores avoids coincident gradients, since
each earlier gradient excludes at most one choice.
\end{proof}

If $s,t$ win at $p,p'$ respectively, adding the two optimality
inequalities cancels the weights and gives
\begin{equation}\label{eq:mono}
                  (s-t)\cdot(p-p')\ge0 .
\end{equation}
Testing a winner $s$ for $F(p)=\min_s\{|p-s|^2+c_s\}$ at $p'$ also gives
\begin{equation}\label{eq:stepcost}
   F(p')-F(p)\le |p'-p|^2+2(p'-p)\cdot(p-s).
\end{equation}
Fixed coordinates simply contribute to the constants $c_s$.

\begin{lemma}[Movement within a cell]\label{lem:movement}
In each strict winning cell of a power rule fix a point $P$ of its
closure. Fix a linear frame, one coordinate and $a>0$.
Move $x$ towards $P$ along the segment until the chosen coordinate
changes by $a$, wherever this uses at most half the segment. The map is injective, preserves the
strict winner and has absolute Jacobian at least $2^{1-d}$.
\end{lemma}
\begin{proof}
Affine interpolation keeps each image in its strict cell. The chosen
coordinate stays on the same side of $P$, so the translation can be
undone. It determines the fraction travelled, and on its slice all
other coordinates contract by a common factor at least $1/2$.
The linear change of frame cancels in the determinant.
\end{proof}

Thus a move sending correct queries into errors of volume $\eta$
can involve at most $2^{d-1}\eta$ volume. For finitely many moves
sum these bounds. We usually take $P$ to be a contained generator.

\begin{lemma}\label{lem:layers}
For integers $p$ sufficiently large and $1\le L\le p$, put $T=L/p$.
There is a family of $O_d(Lp)$ disjoint closed coordinate boxes in
$V=[0,1]^{d-1}\times[0,T]$ whose union is given off its frontier by
$O_d(Lp)$ power scores with $O_d(\log p)$ bits per coefficient.
On the prism $W=[-5,6]^{d-1}\times[-5T,6T]$, any power rule of error volume at most $c_d T$ and fewer than
$c_d Lp$ misplaced active positives needs $\gtrsim Lp^d$ active
positive generators. The negative generators are unrestricted.
\end{lemma}

\begin{proof}
Write $z=x_d$. For a large even integer $B$ set $h=1/(dp)$,
$s=h/(2p)$ and $u=h/B$.
Fill $V$ with $L$ repetitions of $d$ layers of height $h$,
numbered from $0$ to $d-1$. In layer $0$ alternate positive and
negative stripes of width $s$ in $z$. In layer $i>0$ alternate signs
in coordinate $i$ at width $u$ (Figure~\ref{fig:layers}).
Give the exterior of $V$ the negative sign. This is the ideal pattern.
Shrink each positive box by $p^{-6}$ at every face. Their closures are
now disjoint, at a total volume cost $O_d(Lp^{-5})=o(T)$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
\foreach \k in {0,...,5}{
 \fill[sea!30] (0,{.2*\k}) rectangle (8,{.2*\k+.1});
}
\foreach \k in {0,...,19}{
 \fill[sea!30] ({.4*\k},1.2) rectangle ({.4*\k+.2},2.4);
}
\draw (0,0) rectangle (8,2.4);
\draw (0,1.2)--(8,1.2);
\draw[<->] (-.27,0)--node[left]{$h$}(-.27,1.2);
\draw[<->] (-.27,1.2)--node[left]{$h$}(-.27,2.4);
\draw[<->] (1.7,2.67)--node[above]{$2h$}(4.1,2.67);
\draw[<->] (4.1,2.67)--node[above]{$2h$}(6.5,2.67);
\draw[densely dashed] (4.1,.65)--(4.1,2.75);
\foreach \x/\name in {1.7/{x_1^-},6.5/{x_1^+}}{
 \draw[->,rust,thick] (4.1,.65)--(\x,1.85);
 \fill (\x,1.85) circle(1.7pt) node[above=2.5pt,fill=white,inner sep=1pt]{$\name$};
}
\fill (4.1,.65) circle (1.7pt) node[below=2.5pt,fill=white,inner sep=1pt]{$x$};
\node[right] at (8.1,.6) {layer $0$};
\node[right] at (8.1,1.8) {layer $1$};
\end{tikzpicture}
\caption{Part of two layers before trimming. All three queries lie
on positive stripes (shaded). The probes $x_1^\pm=x+he_2\pm2he_1$
bound the horizontal coordinate of the winner at $x$.}
\label{fig:layers}
\end{figure}

\paragraph{Power scores.}
For each positive box use the affine function $2cz-c^2$, with $c$
the layer midpoint, plus $p^{-10}$ times $2by-b^2$, where $y$ is
the alternating coordinate and $b$ the stripe midpoint. On the trimmed
box the first score has an advantage at least $2hp^{-6}$ over any
other layer. The perturbation is $O(p^{-10})$. Within a layer the
advantage over another stripe is at least $2sp^{-16}$.
Apply Lemma~\ref{lem:facets} with the signed unit coordinate normals.
The multipliers can be inverse polynomial in $p$.

\paragraph{How much can a misplaced generator cover?}
Let $\eta$ be the error against the ideal pattern in $W$. Write $E$
for the ideal negative set. For every strict positive winning cell cut down
to $V$, say $K$, we claim
\begin{equation}\label{eq:badgen}
                  |K|\lesssim |K\cap E|+p^{-2}.
\end{equation}
If its height is at least $4dh$, fix points of $\overline K$
at the two extreme heights. From each $x\in K$ move towards the
farther height by a vertical amount uniform on $[0,dh]$ along
the corresponding segment. The move uses at most half the
segment and stays in $K$. One period of height $dh$ contains
negative stripes of layer $0$ of total length $h/2$. Thus the
image lies in $E$ with probability at least $1/(2d)$. For each
fixed nonzero amount the two choices of endpoint cost at most
$2\cdot2^{d-1}|K\cap E|$ in preimage volume by
Lemma~\ref{lem:movement}. Averaging gives $|K|\le 2^{d+1}d|K\cap E|$.

For shorter spans $K$ meets only boundedly many layers. In a given
layer, integrate along the alternating coordinate. On an interval
the signed excess of positive length over negative length is at
most one stripe width. Hence the excess volume is at most $s$ in
layer $0$ and $uh$ in each other layer. This proves \eqref{eq:badgen}.

For the $b_0$ misplaced active positive generators, the sets
$K\cap E$ in \eqref{eq:badgen} are disjoint errors of the competing
rule. Summing and adding the errors on ideal positives costs
$O_d(\eta+b_0/p^2)$ in volume. Outside this exception and null ties,
each ideal positive query has a positive winner $P$ lying in its
own closed power cell of the competing rule.

\paragraph{Bounding displacements.}
We may now move $x$ towards $P$ in that ambient cell. By
Lemma~\ref{lem:movement}, an image in $E\cap W$ is still won by
$P$ and can be charged to $\eta$.

Measure height in units of $T$. If the largest coordinate displacement
exceeds four, move two in a maximizing coordinate. This stays in
$W$ but leaves $V$, since every other coordinate changes by at
most two. Summing over the $d$ choices costs $O_d(\eta)$.
We may thus assume all displacements are at most four in these units,
so half-segments stay in $W$. If $|P_z-z|>Ch$
with $C=100d$, move towards $P$ by a uniform vertical amount in
$[0,dh]$. As above the image lies in $E$ with probability at least
$1/(2d)$, counting any exit from $V$. Thus $|P_z-z|\le Ch$ apart
from volume $O_d(\eta)$.

In the central half of layer $0$, if $|P_z-z|>2s$, a move by
$s$ reaches the opposite sign. In the central
half of layer $i>0$, if $|P_i-x_i|>100Cu$, a move by $u$ in
coordinate $i$ changes height by at most $h/100$ and again
reverses the sign or leaves $V$. Outside the exceptional sets,
\[
    |P_z-z|\le 2s\quad\text{in layer }0,\qquad
    |P_i-x_i|\le100Cu\quad\text{in layer }i>0
\]
in these central halves. This displacement argument for contained
winners works for any $s<h/4$ with $h/(2s)$ integral and
any transverse stripe width $u$, keeping $T=Ldh$.

\paragraph{Two translates.}
Use points in the central half of layer $0$ in every repetition.
Require the positive sign in $z$ and restrict each horizontal
coordinate to the positive stripes of its own layer in $[1/4,3/4]$.
This leaves volume $\gtrsim T$. The queries $x_i^\pm=x+ih e_d\pm2h e_i$
lie on positive stripes since $2h$ is an even multiple of $u$.
If $\eta/T$ and $b_0/(Lp)$ are sufficiently small, a union bound
over these translations leaves volume $\gtrsim T$ where all
the estimates hold at once. Write $P^\pm$ for the winners at
$x_i^\pm$. Applying \eqref{eq:mono} at $x$ and $x_i^\pm$ gives
\[
             \pm2(P_i^\pm-P_i)+i(P_z^\pm-P_z)\ge0 .
\]
The last term is $O_d(h)$. The two signs give $|P_i-x_i|\lesssim h$
for every $i<d$. Since also $|P_z-z|\le2s$, a single generator
accounts for volume $O_d(sh^{d-1})$. Dividing $T$ by this volume
gives the asserted lower bound.
\end{proof}

\subsection{Choosing the number of layers}\label{sec:layercount}
We treat uniform volume and the lower bound for densities at most
$B\ge1$ together. For the latter, give a test region of volume $v$
mass $\min(1,Bv)$ uniformly and spread the remainder uniformly on
its complement. Both densities are at most $B$. Take $B=1$ for volume.

Apply the similarity taking $[-5,6]^d$ to $Q$. Put
\[
 m=\lfloor q/A\rfloor,\qquad r=\min(m,aB/\epsilon),\qquad
 p=\lfloor\sqrt{mr}\rfloor,\qquad L=\lfloor m/p\rfloor ,
\]
taking $r=m$ at zero error. Choose $A$ large for the score budget,
$a$ small and then $\epsilon_d$ small so $r\ge4$ for large $q$.
Thus $1\le L\le p$, $m/2\le Lp\le m$ and $T=L/p\ge1/(2r)$.
The scaled prism $W$ has volume $T$. Its conditional error is at
most $\epsilon/\min(1,BT)\le\max(\epsilon_d,2a)$. Before scaling,
the error volume is at most $11^d T\max(\epsilon_d,2a)$, within
the allowance of Lemma~\ref{lem:layers}. This forces
\[
   \gtrsim Lp^d\asymp q^{(d+1)/2}\min(q,B/\epsilon)^{(d-1)/2}
\]
active positives even with at most $c_dq$ misplaced ones. For
$B=1$ this is order $q\min(q,1/t)^{d-1}$, interpreting $1/t$ and $B/\epsilon$ as infinite at zero.

\subsection{The additional cost of a margin}\label{sec:margin}
For this argument competitors are ordinary sites. Again use the
cube $[-5,6]^d$ before scaling. Write $g=11\gamma$ and take
$m=\lfloor q/A\rfloor$ as above. Pick a dyadic number $b$ between
$C\epsilon/m$ and $2C\epsilon/m$ for a large fixed $C$.
In $[0,1]^{d-1}\times[0,2mb]$ alternate $m$ positive and $m$
negative stripes in $z$ of width $b$, starting positive. Take the
negative label outside. By decreasing $\epsilon_d$ we have
$2mb<1$. The closed positive boxes are disjoint. Their height
midpoint scores have gaps at least $2b^2$ on their own boxes, so
Lemma~\ref{lem:facets} gives at most $q$ scores with
$O_d(\log(2q/\epsilon))$ bits.

At a successful positive query $x$ with winner $P$ discard the
points with any coordinate displacement above four by the two-unit
test of Lemma~\ref{lem:layers}, this time in the original coordinates.
Then discard the points with $|P_z-z|>2b$ by a move of $b$.
Each discard costs $O_d(11^d\epsilon)$ in volume. Thus on volume
$\gtrsim mb$ we have three successful queries
$x,x+be_d,x+2be_d$ of signs $+,-,+$, both outer winners obeying
the height bounds. Indeed we can start at any positive stripe
except the last and subtract the three translated exceptional sets,
taking $C$ sufficiently large. Write $P,U,V'$ for the respective
winners. Strict changes and \eqref{eq:mono} give
$0<U_z-P_z<V'_z-P_z\le6b$.
The squared distance difference between $U$ and $P$ is negative
at the middle query. At $x$ it therefore satisfies
\[
    0<|x-U|^2-|x-P|^2\le12b^2,\qquad |x-U|-|x-P|>g .
\]
In particular $g<\sqrt{12}\,b$. For $g>0$, we have
$|x-P|\le12b^2/g$. Together with the height bound this limits the
volume served by $P$ to $O_d(b(b^2/g)^{d-1})$. Consequently
$\gtrsim q(\gamma/w^2)^{d-1}$ sites are necessary.
Since $b\asymp\epsilon/q$, the restriction $g<\sqrt{12}\,b$ also
gives the impossibility threshold. For $\epsilon\ge1/q$ we have
$1/t\le q$, so the layer example supplies the other term of the
maximum. Below $1/q$, if $\gamma\ge t^3$ then $\gamma/w^2\ge1/t$
and the margin example alone suffices. The examples may differ
since the minimum is maximized over targets. This completes Theorem~\ref{thm:joint} and the lower
estimates of Theorem~\ref{thm:boxes}.

\subsection{Finishing the upper bound for boxes}
For $\epsilon\ge1/q$ use Theorem~\ref{thm:joint}. For positive
$\epsilon<1/q$ the following proof works for arbitrary labellings
constant on the open cells cut out by at most $2q$ coordinate
levels per axis. Add $0$ and $1$ to the lists and write $D(x)$
for the least distance of any coordinate to its list. Ignore
$D(x)<a$ with $a=c_0 w$, at cost at most $2d(2q+2)a\le\epsilon$.
Choose $a\le r\le1/q$.

On each axis the retained set is a union of closed intervals, possibly
singletons. Include their endpoints and equally subdivide intervals
of length $\ell>0$ into $\lceil\ell/r\rceil$ parts. Each axis costs
$O(q+1/r)=O(1/r)$ points. From the product keep just the points
with $D\le10\sqrt d\,r$. On some axis such a point is within
$10\sqrt d\,r$ of an endpoint of its own interval. Each interval
offers only boundedly many such choices. This costs $O_d(qr^{1-d})$
points. Add maximal $b/4$-separated sets within $b\le D<2b$,
doubling $b$ from $4\sqrt d\,r$ onwards. Packing in $O(q)$ strips
of width $O_d(b)$ gives the same total order. Use true labels.

If $D(x)\ge4\sqrt d\,r$, the net gives a gap at least $3D(x)/4$.
Otherwise the nearest full product point $y$ lies in the same
component interval on every axis because the endpoints are present.
Thus $|x-y|\le\sqrt d\,r$ and $y$ survives the cutoff. A wrong net
point is at least $4\sqrt d\,r$ away. Any wrong product point $z$
crosses to another component on some axis, adding at least $2a$
to the absolute displacement there, with no decrease on the others.
Hence $|x-z|^2-|x-y|^2\ge4a^2$. For $|x-z|\le2\sqrt d\,r$ this
gives a gap at least $4a^2/(3\sqrt d\,r)$, and farther points lose
by at least $\sqrt d\,r$. With $c_1$ a sufficiently small constant,
take $r=\min\{1/q,c_1a^2/(4\gamma)\}$, interpreting the second
term as infinite at zero. The margin range ensures $r\ge a$.
Rounding by a small multiple of $t^4$ preserves the gap and labels.

Finally at zero error use the product of close symmetric pairs
about every distinct endpoint on each axis, with one arbitrary
coordinate for an empty list. Use equal offsets smaller than a
quarter of every nonzero gap. On the line each change of interval
occurs at the corresponding level, by the midpoint rule. The
product therefore gives exactness in every open coordinate cell
of $\mathbb R^d$. At a point of an extended level away from the
true frontier, all incident cells have the same label. Every tied
winner comes from one of these cells. This proves the global
assertion of Theorem~\ref{thm:boxes}.

\section{Bounded densities and sheared boxes}\label{sec:shear}

Here $\gamma=0$. We allow a probability law on $Q$ of density at
most $B\ge1$, chosen with the target as in Section~\ref{sec:layercount}.

\begin{proposition}\label{prop:density}
For large $q$ and $0<\epsilon\le\epsilon_d$, the worst minimum
number of ordinary sites for coordinate boxes as in
Theorem~\ref{thm:boxes}, over both targets and laws, has order
\[
             q^{(d+1)/2}\min\{q,B/\epsilon\}^{(d-1)/2}.
\]
The same order holds for arbitrary convex partitions when
$B/\epsilon\le q$. The lower bound counts only active positive
generators and holds for power competitors with at most $c_dq$
misplaced active positives.
\end{proposition}

\begin{proof}
Volume error $\epsilon/B$ suffices for every such law, so the
upper bounds follow from Theorems~\ref{thm:joint} and~\ref{thm:boxes}.
Section~\ref{sec:layercount} gives the matching lower bounds.
\end{proof}

\subsection{The effect of a common shear}

The $q^d$ ceiling for coordinate boxes depends on orthogonality.
Use boxes in $(u,y,z)$ with $u_i=x_i-Ky$ for $1\le i\le d-2$,
measuring distances in $(x,y,z)$.

\begin{theorem}\label{thm:shear}
Fix $d\ge3$ and let $q$ be large. For any integer $k$ with
$k_0\le k\le c_d\sqrt q$ and $K\in\{1,k\}$ there is a binary
target with at most $q$
power scores and disjoint positive boxes in these sheared coordinates,
with $O_d(\log q)$ bits per coordinate and weight. For each $B\ge1$
there is a law of density at most $B$ for which zero-margin error at most
\begin{equation}\label{eq:shearerror}
              \frac{c_d}{Kk}\min\left(1,\frac{B}{qK^2 k^4}\right)
\end{equation}
requires $\gtrsim q^d(Kk)^{d-2}$ active positive generators in
their own closed cells, with activity measured on $Q$ as in
Section~\ref{sec:layers}. This holds for ordinary sites and for power
competitors with at most $c_d q/k$ misplaced active positives.
Negative generators are unrestricted.
\end{theorem}

In particular, for uniform volume and $0\le\epsilon\le c_d/q$,
the lower bounds for $K=k$ and $K=1$, respectively, are
\[
   q^d\min\{q,(q\epsilon)^{-1/4}\}^{d-2},\qquad
   q^d\min\{\sqrt q,(q\epsilon)^{-1/5}\}^{d-2}
\]
up to dimensional factors. At zero error use the first entry in
each minimum. Indeed, for general $B$ take $k$ to be a small
constant times
\[
 \begin{cases}
 \min\{\sqrt q,(B/(q\epsilon))^{1/8},\epsilon^{-1/2}\},&K=k,\\
 \min\{\sqrt q,(B/(q\epsilon))^{1/5},\epsilon^{-1}\},&K=1,
 \end{cases}
\]
rounded down whenever the minimum is sufficiently large. In three
dimensions the varying shear gives order at least $q^4$ at volume
error $c_d q^{-5}$.

\begin{proof}[Proof of Theorem~\ref{thm:shear}]
We use one coordinate $y$ to control the winner in all $d-2$
directions of $x$. To compare two nearby queries differing in
$x_i$ alone, we first move in $y$ until both $y$ and $u_i$ can be
controlled. One diagonal step then changes $x_i$ while keeping
$u_i$ fixed. We return along $y$ and close the path by a single $x_i$ step.
The changes in the minimum power score then sum to zero.

\paragraph{The boxes.}
Take $m=\lfloor q/C_d\rfloor$ with $C_d$ large and choose $c_d$
so that $k^2\le m/40$. Put
\[
 M=k^2,\quad N=k/K,\quad D=1/(KM),\quad
 H=\delta=D/m,\quad \Delta=k\delta=1/(mKk).
\]
The base is $[-1,2]^{d-2}\times[0,D]$ in $(u,y)$. Over the full
base put $m$ positive slabs of half-height $H/(8m)$ centred at
$z=(j+1/2)H/m$, $0\le j<m$. Call these the receivers. In each
height interval $[(2+2i)H,(3+2i)H]$, $0\le i\le d-2$, put
positive stripes extending throughout this interval and the base
except for the restriction in the following table.
\[
 \begin{array}{c|c|c|c}
 i & \text{coordinate} & \text{centres} & \text{half-width}\\ \hline
 0 & y & j\delta\pm\delta/4,\quad 1\le j<m & \delta/10\\
 i\ge1 & u_i & j/m\pm2\Delta,\quad 0\le j<m & \Delta/10 .
 \end{array}
\]
All other points are negative, up to boundaries. These closed boxes
are disjoint for large $k_0$ since $m\Delta=1/(Kk)$.

For a height centre $c$ use the affine score $2cz-c^2$, adding
for a stripe of centre $b$ in coordinate $v$ a small common positive
multiple of $2bv-b^2$. Midpoints between successive distinct height
centres lie in gaps, as do midpoints within each stripe list.
Thus each score strictly dominates the other positive scores on its
closed box. Since the midpoint gaps are inverse polynomial in $m$,
the stripe multiplier can be too. Lemma~\ref{lem:facets} now gives
$O_d(m)$ scores of logarithmic bit length.

Put $C=3+2(d-2)$ and let $G$ be the box $[-10,10]^d$ in the
coordinates $(x,y/D,z/(CH))$. A fixed rational similarity maps
the physical cube $[-10,10]^d$ into $Q$, hence also $G$.
If needed, scaling all target affine scores by a small common
inverse power of $m$ and adding the sum of the coordinates to
each puts every target generator inside $Q$. Give the image of
$G$ mass as above. Since its volume is comparable to $DH$, the
error volume $\eta$ in $G$ before scaling and the number $b$ of
misplaced active positives there satisfy
\begin{equation}\label{eq:shearloss}
             \eta\le a DH/(Kk),\qquad b\le a m/k
\end{equation}
for any fixed small $a>0$ by reducing $c_d$ in the theorem.

\paragraph{What a positive winner must satisfy.}
Test points in the middle halves of the height and stripe intervals.
Call a test successful if its unique winner $S$ is a contained
positive generator with $|S_z-z|\le12CH$ and with
\begin{equation}\label{eq:shearcontrol}
 \begin{array}{ll}
 |S_z-z|\le2H/m &\text{on receivers},\\
 |S_y-y|\le100C\delta &\text{on the $y$ stripes},\\
 |u_i(S)-u_i|\le100C\Delta &\text{on the $u_i$ stripes}.
 \end{array}
\end{equation}
Apart from misplaced winners, failures have volume $O_d(\eta)$
by Lemma~\ref{lem:movement} applied in the following frames.

First move six units in a coordinate of largest departure in the
frame of $G$ if the departure exceeds twelve. This stays in $G$
and leaves the positive bounding box $[-1,3]^{d-2}\times[0,1]^2$
in that frame, since $KD\le1$. Thereafter all half-segments stay
in $G$. For violations of \eqref{eq:shearcontrol} move respectively
$H/(2m)$ in $z$, $\delta/4$ in $y$, or $\Delta$ in $u_i$.
Each move lands in a negative gap or leaves the base. In the last
two cases the height changes by less than $H/4$. Each of these
finitely many tests therefore charges only $O_d(\eta)$ volume.

\paragraph{Paths and probes.}
Choose $Y$ uniformly from the union of intervals of radius
$\delta/100$ about $j\delta$, $m/4\le j\le m/2$, and $Z$ uniformly
from the intervals of radius $H/(100m)$ about all receiver centres.
For each $i$ choose $j_i$ uniformly from $0,\ldots,m-1$, $r_i$
uniformly from $M,\ldots,2M-1$, and $a_i$ uniformly from
$[-\Delta/100,\Delta/100]$. Make all these choices independently.
Set $X_i=j_i/m+a_i+K(Y+r_i\delta)$ and $P=(X,Y,Z)$.
For each $i$ and sign $\sigma=\pm1$, join $P$ to
$P'=P+\sigma\Delta e_i$ by the path
\[
 P\longrightarrow U=P+r_i\delta e_y
 \longrightarrow U'=P'+(r_i+\sigma N)\delta e_y
 \longrightarrow P'.
\]
The first and last legs use steps of size $\delta$ along $y$.
The intervening diagonal preserves
$u_i(U)=u_i(U')=j_i/m+a_i$ since $KN\delta=\Delta$.
Both legs have at most $3M$ steps. Every node is inside a receiver,
with $D/5<y<4D/5$ and each $u_l$ within $O(1/m)$ of $j_l/m$,
since $3M\le3m/40$ and $KM\delta=1/m$.

At each node $W$ test $W$ and two probes shifted by
$\pm(\delta/4)e_y$ with heights replaced by independent uniform
heights in the middle half of the $y$ stripe layer. At $U'$ also
test two probes shifted by $\pm2\Delta v_i/|v_i|^2$ where
$v_i=e_i-Ke_y$, with heights drawn in the same way in the
$u_i$ stripe layer. Relative to its node, a probe shifts $y$ by at most $k\delta$
since $2K/(1+K^2)\le1$, and each $u_j$ by at most $2\Delta$. They put the tested
coordinate within $\delta/100$ or $\Delta/100$ of its intended
stripe centre, so all tests lie in the required middle halves.

At a node where all tests succeed, its winner $S$ satisfies
\begin{equation}\label{eq:shearpin}
 |S_y-W_y|\lesssim\delta,\qquad
 |u_i(S)-u_i(W)|\lesssim\Delta\quad(W=U'\text{ only}).
\end{equation}
Indeed, a winner $A$ at a probe $R$ satisfies
$(A-S)\cdot(R-W)\ge0$ by \eqref{eq:mono}. The height term costs
$O_d(H^2)$. Using both signs and \eqref{eq:shearcontrol} gives
the first estimate with extra cost $O_d(H^2/\delta)$ and the
second with extra cost $O_d((1+K^2)H^2/\Delta)$. These are
absorbed since $H=\delta$ and $K\le k$.

\paragraph{Simultaneous success.}
The density of $P$ is $O_d(1/(DH))$. Given $Y$, the $mM$ possible
centres of $X_i$ are equally spaced by $K\delta=\Delta/N$.
At most $O(N)$ intervals overlap, giving marginal density
$O(N/(mM\Delta))=O(1)$, independently in each coordinate.
This bound on the joint density of $P$ also holds for any fixed
step number from $P$ or $P'$ and its $y$ probes, by translation
and the height replacement. We bound the probability of failure
and use of a step by the unconditional failure probability for
the fixed translate.

At the diagonal endpoints and their probes the density bound is
$O_d(Kk/(DH))$. Indeed, fixing $r_i$ raises the bound for the
$i$th coordinate to $O(1/(m\Delta))=O(Kk)$. All these tests
are supported on
\[
        u_i\in E_i=\bigcup_{j=0}^{m-1}[j/m-4\Delta,j/m+4\Delta].
\]
This support restriction compensates for the higher density when
we count misplaced winners.

In the coordinates $(u,y,z)$, of Jacobian one, slice each misplaced
strict cell within the base and the relevant height range. For the
receivers slice in $z$ over $[0,H]$, and for each stripe layer in
its stripe coordinate. The cell cuts each fibre in an interval.
Each complete period has at least as much negative as positive
length. The two partial periods contribute positive length at most
$O(H/m)$, $O(\delta)$ and $O(\Delta)$ for receivers, $y$ stripes
and $u_i$ stripes respectively. Summed over the cells, the negative
volumes cost at most $\eta$ by disjointness, since all the slices
are inside $G$. At fixed steps the first two partial-period bounds
integrate to $O_d(bDH/m)$ in total. At diagonal endpoints $u_i$
is fixed along both these types of fibre, so restricting to $E_i$
saves a factor $O(m\Delta)$. In the $u_i$ layer use whole fibres,
giving $O_d(b\Delta DH)$, the same bound.

The failure probability, including probes, is
$O_d(\eta/(DH)+b/m)$ per fixed step and $O_d(Kk\eta/(DH)+b/m)$
per diagonal endpoint.
By \eqref{eq:shearloss} and $M=k^2$, the chance of any endpoint
failure is $O_d(a)$ and the expected number of internal failures
is $O_d(ak)$. Markov's inequality and a union bound give probability
at least $1/2$ that all endpoints succeed and every leg has at most
$k$ failures.

\paragraph{A closed path.}
Fix $i,\sigma$ on this event. Skip failed nodes and close the path
by the step from $P'$ back to $P$. Apply \eqref{eq:stepcost} on
each step using the winner at the \emph{arrival} point to bound
the score at departure. The left sides sum to zero. A jump of
$\ell$ steps in $y$ contributes at most $O_d(\ell^2\delta^2)$
by \eqref{eq:shearpin}. On each leg,
$\sum\ell^2\le 6M+k^2$ since $\sum\ell\le3M$ and
$\sum(\ell-1)\le k$. The diagonal costs $O_d(\Delta^2)$ since
at $U'$ we have $|S_i-U'_i|\lesssim\Delta+K\delta\lesssim\Delta$.
For the winner $S$ at $P$ the last step therefore gives
\[
             0\le O_d(\Delta^2)+2\sigma\Delta(X_i-S_i).
\]
Both signs force $|X_i-S_i|\lesssim\Delta$ for every $i$.
Together with the $y,z$ bounds this confines $P$ per winner to
volume $O_d(\Delta^{d-2}\delta H/m)$. The density of $P$ and
success probability at least $1/2$ now force
$\gtrsim DH/(\Delta^{d-2}\delta H/m)=m^d(Kk)^{d-2}$
contained active positive generators.
\end{proof}

\section{Concluding remarks}
At zero margin, what is the order of $N_d(q,\epsilon,0)$ when
$q\epsilon\to0$? The plateau at $q^d$ for coordinate boxes can
disappear even under a fixed shear in dimension at least three
(Theorem~\ref{thm:shear}). How does the cost for a fixed nonorthogonal
frame vary with $\epsilon$ below $1/q$?

For binary power diagrams in dimension $d\ge3$, the companion
paper~\cite[(1.1) and Theorem~7.1]{Comp} gives polynomial upper bounds for exact agreement
and examples forcing $\gtrsim q^{3\cdot2^{d-2}-1}L(q)$ ordinary sites,
where $L(q)=2^{\log_2^*q}$. The same lower bound holds even at
volume error $q^{-B_d}$ for some $B_d$. In dimension three can
a binary diagram with at most $q$ generators still force
$\gtrsim q^5 L(q)$ sites at error $c/(q^3L(q))$ for some fixed
$c>0$? For asymptotically larger errors, Theorem~\ref{thm:joint}
rules this out for all convex partitions.

At fixed small positive error and zero margin, individual denominators
of order $q^{3/4}$ suffice at the optimal site count, while a common
mesh requires spacing at most order $q^{-3/2}$
(Appendix~\ref{sec:grid}). What is the cost at intermediate spacings
$t^3\ll h\ll w$ even in dimension three?

\section*{AI statement}
OpenAI GPT-6.3 Astra, Anthropic Claude Fable 5.2 and Google Gemini 4
Carbon assisted with the proofs, review and revision.
The author takes full
responsibility for all mathematical results and the contents of this manuscript.

\appendix
\section{A construction using pairs across facets}\label{sec:pairs}

At zero margin we can remove the minimum depth in \eqref{eq:flow4}
over every column satisfying \eqref{eq:column}. The site count stays
the same up to a constant, but a site's label may differ from its
local class. A single family of curves serves all normal directions.

\subsection{Which columns to keep}
Put $s=c_dt$ with $c_d$ small and fix $B\gg M\gg A\gg C\ge100$,
where $C$ bounds the angular errors below. Take successive ratios
at least $10^6$. Write $u_F$ for the inward unit normal. For $y\in F$
let $r_F(y)=D_F(y)$ and let $H_F(y)$ be the greatest depth on the
ray $y+\delta u_F$ at which $F$ is still a closest facet of its body.
The normalized slacks must all exceed or equal $\delta$, so $H_F$
is continuous, concave and piecewise affine. Both $r=r_F(y)$ and
$H=H_F(y)$ retain at least nine tenths of their values within
$r/10$ in the facet plane, by concavity on the disk. Coning this
disk to the top of the column gives
\begin{equation}\label{eq:halfcol}
 y+a u_F+v\in\operatorname{int} K
 \quad(0<a\le H/2,\ v\perp u_F,\ |v|<r/2).
\end{equation}
Keep a query $x=y+\delta u_F$ of depth $0<\delta<s/2$ if some
closest facet satisfies
\begin{equation}\label{eq:column}
                    r\ge Bs,\qquad rH\ge Ms^2 .
\end{equation}
The first test costs $O_d(qs^2)$ by \eqref{eq:flow2}. For the
second, parametrize $F$ by a nearest ridge foot and the inward
distance $r$ from it. These coordinates have unit Jacobian off ties.
The nearest-ridge condition cuts each fibre to an interval $[0,R]$
by linear inequalities. Its height profile $f(r)=H_F(y)$ satisfies
\[
                 \int_{\{rf(r)<U\}} f(r)\,dr\le3U .
\]
Indeed the right half contributes at most $U$. At any charged
$r\le R/2$, concavity towards $R$ gives $f(v)\le2f(r)$ for
$0\le v\le r$. Integrate and take the supremum over such $r$.
Now use $U=Ms^2$ and sum the ridge measures by \eqref{eq:flow2}.

\subsection{A common graph without sectors}
Use all facets together and set
\[
 \alpha(p)=\min\left(1,\min_F\left\{
      \frac{s}{\max(s,D_F(p))}+(|l_F(p)|/s-10)_+\right\}\right),
\]
where $D_F(p)$ again refers to the foot and $l_F$ is signed plane
distance. This function has Lipschitz constant $2/s$, a positive
minimum and compact sublevels below one. At each point select
the facet with largest $D_F$ among $|l_F|\le16s$, using fixed
priorities and a fixed fallback line if the list is empty.
Smooth the selected normal projectors by convolution with a smooth
probability kernel at scale $s$ supported on the $s$-ball.
When $\alpha(p)$ is small a minimizing facet at $p$ has clearance
at least $s/\alpha(p)$ and plane distance at most $11s$. It remains
eligible throughout $B(p,3s)$ with a loss of at most $3s$ in
clearance. Thus all selected projectors there differ from its
projector by $O(\alpha(p))$ by \eqref{eq:flow3}. In $B(p,2s)$
the top eigenvalue of the convolution is separated by at least
$1/2$. A local unit top eigenvector $e$ satisfies
\[
        \sin\angle(e,u_F)\lesssim\alpha(p),\qquad
        |De|\lesssim\alpha(p)/s
\]
for this minimizing facet. Indeed subtract the fixed projector
before differentiating the convolution and project the
differentiated eigenvector equation onto $e^\perp$.
For $v\perp e(p)$, $|v|\le a's$ with $a'$ small, the change in
the minimizing plane distance is $O(a's\alpha(p))$ and the
reciprocal term grows by a factor at most $1+2a'$. Reversing
the comparison with the minimizer at $p+v$ works because its
estimate on the $2s$-ball also controls $e(p)$. This proves
\eqref{eq:flow9} with local signs.

To adapt Lemma~\ref{lem:graph}, orient each trajectory separately.
Let $P(p)$ project onto the top eigenline. Starting with either
unit vector $v$ on this line, solve
\[
                  p'=v,\qquad v'=DP(p)[v]v .
\]
Differentiating $P^2=P$ gives $P\,DP[v]P=0$. Thus the vector field
is tangent to the constraints $Pv=v$ and $|v|=1$. The same clock
$T$ as in the lemma gives $|d\alpha^2/dT|\le4$ and
$|dv/dT|\lesssim1$. Starting at $\alpha\le2a$, the trajectory
therefore exists for $|T|\le20\beta$ and turns by $O(\beta)$.
Its projection on the initial tangent has speed above $.99$.

When two trajectories approach within $\nu s$, choose their signs
to give a positive scalar product there. The derivative bound on
the $2s$-ball gives an initial angle $O(\nu)$, and the turn bound
keeps the scalar product above $.99$ throughout the comparison.
Match the trajectories $\xi,\zeta$ by imposing
$w=\zeta(\sigma)-\xi\perp\xi'$ as in \eqref{eq:flow10}.
The positive scalar product gives the initial match within a
shift of at most $2\nu s$ along $\zeta$.
While $|w|\le5\nu s$, the local derivative estimate gives
$|\zeta'(\sigma)-\xi'|\lesssim\alpha(\xi)|w|/s$. Hence
\[
  \sigma'=\frac{1-w\cdot\xi''}{\zeta'(\sigma)\cdot\xi'},
  \qquad |\sigma'-1|+|w'|\lesssim\alpha(\xi)|w|/s .
\]
After the initial shift, $|w(0)|\le3\nu s$. Gronwall's inequality
in clock time keeps $|w|\le4\nu s$ for $|\Delta T|\le6\beta$,
and \eqref{eq:flow9} gives the factor-two clock comparison.

Reversing an orientation exchanges the halves of a short arc and
preserves its tube. Thus the cover \eqref{eq:flow12} holds with
$z-y$ perpendicular to the line at $y$. Transport this vector
along the extension as in the lemma. The connector projects
monotonically on the extension's initial tangent, and at its far
end either sense of travel on the receiving arc is available.
For multiplicity, fix one orientation and one transported frame on
the reference arc through $x$. Compare each approaching arc in
whichever sense agrees there. This gives the same signed clock and
offset bins on the reference arc. The estimate \eqref{eq:flow11}
in that frame still excludes two centres in one bin, since either
direction of the second trajectory remains in its short tube for
clock length $b/5$ from its centre. For the length bound on each
arc in a $2s$-ball use its own direction of monotone projection.

Consequently, for every $y\in F$ of clearance $r\ge Bs/10$
the $4s$-ball about $y$ has coverage within $s/100$, continuation
in either sense and tangent error at most $Cs/r$ in sine from
$u_F$. Indeed $\alpha\le2s/r$ on this ball and \eqref{eq:flow3}
compares the minimizing disk to the disk at $y$. Increase $B$ to meet the coverage threshold.

\subsection{Which side gets which label?}
Use the same deep nets as before. Form the first and last patch
contacts for triples obeying \eqref{eq:column} and
$As^2/r\le\delta\le s/2$, using a single union per body.
In addition place a provisional centre $p$ wherever a piece
crosses a facet $G$ with clearance at least $Bs/4$, including a
crossing at a piece endpoint. Merge coincident
centres, whose normal lines agree. On the whole piece the projection
along $u_G$ has derivative of constant sign and magnitude at least
$.99$. Two increasing crossings of one body would put the earlier
one strictly outside the supporting halfspace at the later one.
For two decreasing crossings interchange their roles. This bounds
the number per body on each piece by two. The strip counts of
Section~\ref{sec:flow} give $O_d(qs^{1-d})$ sites altogether.

Replace $p$ by $p\pm\sigma n$ on its normal line, with $\sigma>0$
chosen at the end. At the cube boundary the broad disk lies in
a cube face and only the inward site is used. For each retained
direction $n$ assign the label of the first facet $J$ reached at
$h=p+\ell n$, $0\le\ell\le s/4$, satisfying
\begin{equation}\label{eq:eligible}
 u_J\cdot n\ge .9,\qquad R=r_J(h)\ge Bs/3,\qquad
                       H_J(h)\ge Ms^2/(4R).
\end{equation}
At a tie, \eqref{eq:halfcol} places a short forward segment inside
both bodies, so they coincide. If the list is empty use any label.

For $\delta\ge s/2$ the nets win against all wrong sites if
$\sigma<s/1000$. For retained queries of depth at least $As^2/r$
below this threshold, the descent argument of Section~\ref{sec:flow}
works against the provisional centres and wrong patch samples.
Indeed the half derivative is at most $-.99\delta/32+Cs^2/r<0$.
The same earlier-visit argument proves that the closer contact
was sampled. The deeper triples form a compact set when taken
with the closed depth bounds above. Each centre has a strictly
positive disadvantage there against the nearest sample of the
body, by continuity and finiteness. This persists for sufficiently
small $\sigma$.

\subsection{Queries very close to a facet}
Now $0<\delta<As^2/r$. Starting within $s/100$ of $x$ and moving
along the graph to $F$ gives a centre within $s/25$, since the
motion has length at most $2(s/100+\delta)$. A winner therefore
lies within $s/20$ for small $\sigma$. Consider a wrong patch
sample or a provisional centre $p$ with $|p-x|\le s/10$.
Both are outside the open body of $x$. Put $v=u_F\cdot(p-y)$
and $D=|v|<s/8$. For $D>0$ follow the graph to $F$ to reach a
centre $z$ within length $2D$. Its clearance and height are at
least $.9$ of the values at $y$. Its inward member has the correct
label by \eqref{eq:eligible} at length zero. If $\theta$ bounds
the sine of the tangent error along this motion, the tangential
displacement is at most $2D\theta$, giving
\begin{equation}\label{eq:second}
        |p-x|^2-|z-x|^2\ge D^2-2\delta v-4sD\theta .
\end{equation}
For $v>0$, the column over the foot of $p$ gives
$D\ge .9 H_F(y)$. With $\theta\le Cs/r$ this leaves at least
$D^2/2$.

For $v<0$ the same gain follows if another disk at $h\in J$
has
\begin{equation}\label{eq:otherdisk}
 |p-h|\le16D,\qquad R=r_J(h)\ge Bs/10,\qquad D\ge As^2/(16R).
\end{equation}
The whole motion is within $4s$ of $h$. Comparing with the disk
of radius at least $.9r$ at the foot of $p$ on $F$ gives
\[
 \theta\le Cs/R+40D(1/r+1/R),\qquad
 4s\theta\le (64C/A+1760/B)D<D/2.
\]
For a wrong patch sample of supplying depth $\delta'$ and
clearance $R'$ we have $D\ge\delta'/8$ by the patch cylinder.
Use the perpendicular foot of the sample $p$ on its supplying
facet for $h$. Then $R\ge .9R'$,
$|p-h|\le2\delta'$ and $\delta'\ge As^2/R'$, verifying
\eqref{eq:otherdisk}.

If $v=0$, proximity and clearance put $p$ in the relative interior
of $F$. It cannot then be a patch sample, since each patch is in
an open body. Finally let $p$ be a centre with $v\le0$. Choose $n$ with
$u_F\cdot n>0$, hence at least $.99$ by \eqref{eq:flow3}.
The ray reaches $F$ at length $\ell_F=D/(u_F\cdot n)\le2D$,
where $F$ meets \eqref{eq:eligible}. Also $n\cdot(x-p)>0$.
For $D>0$ the segment from this hit to $y$ cannot cross the
plane normal to $n$ at $p$, since the two broad disks would
intersect in their relative interiors. For $D=0$ the planes
coincide locally. Adding $\delta u_F$ gives the strict sign in
either case. Thus the member pointing along $n$ is present and
beats its mate. If its label is wrong there is an earlier
eligible hit $h$ at $\ell_J<\ell_F$. By \eqref{eq:halfcol} the
ray lies in that other open body for the next
$\min(H_J(h)/2,s/4)$ units, which cannot include the hit on
$F$. Consequently
\[
    D\ge .99\ell_F>.49H_J(h),\qquad |p-h|\le2D .
\]
This supplies \eqref{eq:otherdisk} again. All uses of
\eqref{eq:second} left at least $D^2/2$ and the nonzero distances
from the finite list of samples and centres to facet planes have a
positive minimum. One sufficiently small displacement $\sigma$
therefore works for all queries, also keeping distinct pairs apart.
The direct comparison of mates holds for every positive $\sigma$.
The discarded volume is $O_d(qs^2)\le\epsilon$ on choosing $c_d$
small after fixing the other constants. This proves the site count
in \eqref{eq:cost} at zero margin, without a precision guarantee.

\subsection{A finite list of allowed normals}
Suppose the class frontier in the ambient space consists of $n$ closed convex facet
pieces of a polyhedral subdivision, with directions in a fixed
finite list of normals. No piece meets the relative interior of
another and each separates two open classes. For $q$ power scores it
suffices that the genuine separating facets have these directions,
as then \(n=O_{\mathcal U}(q)\). Each full cell has at most two
facets per direction. Indeed the strict full scores have the
same maximum everywhere as the original list by continuity
from the dense tie-free set. If two full cells share a facet
they meet along the entire exposed equality face of their scores.
Three different full cells cannot tie on the same open facet,
since one of their collinear gradients would be intermediate and
its score could never win strictly. Use unmerged opposite-label
facets. For disjoint boxes count their own facets. We now give a direct
zero-margin construction using
$O_{d,\mathcal U}((n+1)^{(d+1)/2}\epsilon^{-(d-1)/2})$ sites,
where $\mathcal U$ is the list of directions.

Clip to \([-2,3]^d\). Let \(\kappa\) be the least sine between
distinct directions or one for a single direction. Take
\(h=c_{d,\kappa}\sqrt{\epsilon/(n+1)}\), \(R=1000/\kappa\).
Discard the \(Rh\) neighbourhoods of relative boundaries of
clipped facets. This costs \(O_d(nR^2h^2)\le\epsilon\).
Indeed projection to the facet plane gains one thickness factor.
Its inner strip has volume \(O_d(Rh)\) in this plane by slicing
in coordinate directions, since a point of boundary distance $r$
can reach the boundary in some signed coordinate direction within
\(\sqrt{d-1}\,r\). For the outer strip add a segment of half-length
\(Rh\) along each coordinate successively and use convexity on
the fibers. Take \(Rh\) sufficiently small. At a retained query $x$
all pieces meeting its \(20h\) ball are parallel. Each fills its
support throughout the open \(Rh\) ball. Two nonparallel ones
would intersect within \(20h+40h/\kappa\) by projection in the
first supporting plane.

For each direction $u$ choose a common transverse lattice of covering
radius \(h/4\) and spacing comparable to $h$. On its parallel lines
add a symmetric pair at each cut by the relative interior of a
$u$-facet. Use common normal offsets \(\pm\sigma\) of magnitude
less than \(h/10\), small enough to be in the correct adjacent
classes and less than a quarter of any positive gap on each line.
Label them accordingly. There are \(O_d(nh^{1-d})\) sites.
Provide additional true-labelled sites at distance at least
\(8h\) from the frontier. In each dyadic distance range
\([r,2r)\) starting at \(8h\) and up to \(1/4\) take an internal
\(r/4\)-net. It costs \(O_d(nr^{1-d})\) by packing balls in $n$
plane strips of width \(O(r)\). Finish at greater distances by
a fixed-size net. This sum has the same order for \(d\ge2\).

A point $x$ farther than \(8h\) has a site closer than the frontier.
At smaller positive distance $D$ the nearest local cut has a site
within \(D+h/2\) by the lattice. A wrongly labelled additional
site would be at least \(D+8h\) away. A wrong nearest site $p$
would therefore belong to a cut of a local facet. Project $x$ onto
its lattice line. The projected point has the same normal coordinate
and label as $x$. Take the first separating cut from the projection
toward $p$. Its two flanking sites are closest among cut sites
on the line at that cut. At the projection the near-side member
is strictly closer than $p$ by the one-dimensional ordering, even
if $p$ is itself the far-side member. By Pythagoras this holds at $x$.
This proves the bound \(O_{d,\mathcal U}(n^{(d+1)/2}\epsilon^{-(d-1)/2})\)
for \(n\ge1\). One site handles the case of an empty frontier.

\section{One ball forcing many sites of each sign}\label{sec:ball}

The disconnected layers of Lemma~\ref{lem:layers} can be joined
at negligible volume cost. To test both signs on the same example
we attach one copy to a convex body and cut a second copy out of it.
Each copy meets the body wall in one flat disk. We give the details
of the cut because the topology of the complement matters here.

\begin{theorem}\label{thm:ball}
For $d\ge2$ and large $q$ there is a binary power rule with at most
$q$ scores, using $O_d(\log q)$ bits per coordinate and weight,
whose positive closure is a piecewise linear (PL) $d$-ball inside
$Q$. For any power competitor of error volume at most $c_d$ on
$Q$, each sign separately has either $\gtrsim q$ misplaced active
generators or $\gtrsim q^{(d+1)/2}$ active generators of that sign.
In particular an ordinary rule needs $\gtrsim q^{(d+1)/2}$ sites
of each sign.
\end{theorem}

Activity and misplacement are measured as in Section~\ref{sec:layers},
for each sign separately. We first work before scaling to $Q$.

\subsection{A tree joining the boxes}

Use Lemma~\ref{lem:layers} with $L=p=m$ and test cube $[-5,6]^d$.
Write $\delta=m^{-6}$ and $a=1-\delta$. Trim each positive stripe
as there, doubling the trim at both ends of the striped coordinate
in layers $i>0$. The volume loss is still $O_d(m^2\delta)$.
At the upper corner of each resulting box $J$ all horizontal
coordinates equal $a$, except that in layer $i>0$ coordinate $i$
is at most $a-\delta$.

Use the affine score $L_J$ and facet companions of the lemma with
a common sufficiently small multiplier $\lambda>0$. Distinct base
gradients and the distinct signed coordinate normals within each
group allow this choice. The closed cell of $L_J$ is $J$.
At a corner, just $L_J$ and its $d$ incident companions tie.
Moving along the sum of the incident outward unit normals
increases all $d$ violations equally. Hence the companions tie
above $L_J$ along an initial segment of an edge of the diagram.
Choose these segments in disjoint corner neighbourhoods.

For $d\ge3$ add the affine functions
\[
                 R_j=K(x_j-a)-M,\qquad 1\le j<d.
\]
Choose $M$ so large that $R_j$ loses for $x_j\le a$ in
$[-24,24]^d$, then $K$ so large that the $R_j$ corresponding to
coordinates equal to $a$ at an upper corner first meet its
outward edge within the chosen segment. They do so simultaneously.
The remaining $R_i$, if present, is strictly lower. The crossing
is a vertex since the companion equalities cut out the line and
the new equality is transverse. Require also that at
$(15,\ldots,15,0)$ all $R_j$ tie above the earlier scores.
In every dimension add frame scores $\Lambda(\pm x_j-20)$,
$1\le j\le d$, with $\Lambda$ large enough that the frame loses
on $[-19,19]^d$ and dominates outside $[-24,24]^d$.
Write $\Phi$ for the maximum of the resulting scores.

In dimensions $d\ge3$ the common winning face of the $R_j$
is a polygon. For each $i<d$ their common winning face with
$R_i$ omitted from the required ties is a three-polytope.
Indeed equality of the indicated coordinates leaves two or three
degrees of freedom. The point with horizontal coordinates $15$
gives relative interior in the first case, and decreasing $x_i$
slightly does so in the second. Each $R_j$ has a full cell by
perturbing towards coordinate $j$. The three-polytopes contain
the polygon as a face, and their graphs together contain all
the crossings. Each has $O_d(m^2)$ inequalities, hence $O_d(m^2)$
edges by Euler's formula. Their combined graph stays connected
after deleting one vertex. In each incident polytope choose a
generic linear functional maximized at the deleted vertex. Every other vertex
can descend along edges to its unique minimum, and the graphs
still share vertices of the polygon.

For $d=2$ use the graph of all bounded nonframe cells. Their union
is a polygonal disk containing $[-19,19]^2$. Along a ray parametrized
by $\|x\|_\infty$ the frame maximum grows faster than any nonframe
score, giving a unique continuous exit radius. This subdivision has
$O(m^2)$ edges by the planar graph bound, obtained by clipping the
whole diagram beyond its bounded cells and using degree at least
three at interior vertices. At a boundary vertex, consecutive edges
in the disk bound a polygon. Detouring around these polygons keeps
the graph connected upon deletion of the vertex. Contract the
boundary cycle of each $J$ to one vertex for choosing a tree.
Uncontracted edges can meet $J$ only at corners, each with just
one outgoing edge.

Choose a generic unit direction close to $e_1$ to have a unique
maximizing graph vertex $v$ with maximum above $14$, while the
test cube projects below $7$. In the plane $v$ is on the outer
boundary. With $v$ deleted take a tree spanning the crossings
for $d\ge3$, or the contracted boxes in the plane. Add a shortest
path from $v$ to this tree, making $v$ a leaf. In higher dimensions
append the outward segments from the upper corners to the crossings.
They meet the graph only at their ends since the $R_j$ lose
beforehand. In the plane take the actual edges represented in the
tree, keeping each box as a single vertex with possibly several
attachments at distinct corners.

Use orthogonal coordinates making the chosen direction the first
axis. On the final edge $[w,v]$ choose a transverse plane $x_1=T$
with $13<T<v_1$, beyond every other vertex and the midpoint of
this edge. The plane misses all the boxes.

\subsection{Thickening the tree by affine scores}\label{sec:joint-thickening}

For each selected edge $E$ take the mean $A_E$ of $d$ winning
scores with affinely independent gradients, including a nonframe
score. This is possible since their differences have rank $d-1$
and the edge belongs to a nonframe cell. Then $\Phi=A_E$ precisely
on $E$. Equality forces all constituents to win on their common
line, on which every other score tied along the edge also agrees.

Keep $\Phi$ with negative labels and add positive scores $f+\tau$
for the $L_J$ and $A_E$. The positive closure is
\[
                       \bigcup_f P_f,\qquad P_f=\{\Phi-f\le\tau\}.
\]
Each old contact lies in the interior, and interpolation towards it
makes the inequality strict. Parallel affine minorants touching
$\Phi$ coincide, so distinct contacts give distinct gradients.
Discard redundant scores. The frame gradients strictly surround
the nonframe gradients, hence the $P_f$ are bounded and shrink to
their contacts as $\tau\downarrow0$. For small $\tau$ the strict
foreign margins give $P_{L_J}$ by enlarging every face of $J$
by $\tau/\lambda$. Call $P_{A_E}$ the tube of $E$.

Cut each tube perpendicularly at the edge midpoint. At each
attachment cut off a cap of the enlarged box where the sum of the
$d$ incident outward coordinate violations of the original box
is at least $-c$. This sum has its unique maximum zero on the
original box at that corner and increases along the entire outgoing
edge by affinity. For small $c>0$ and then small $\tau$, the caps
are disjoint and the attaching tube stays on the cap side.
By compactness at $\tau=0$ all intersections of incident tubes
are near their common vertex and the cuts miss foreign pieces.
Each cut is a full convex disk since it meets the interior.
Group the half-tubes at each old vertex with its cap if present.
These junctions and the trimmed boxes form a tree of pieces.
Truncate at $x_1=T$, keeping $x_1\le T$. Only the last tube occurs
in a slab about this plane, in which its section is a full convex
$(d-1)$-disk $D$ at $T$.

\subsection{The ball and its complement}\label{sec:joint-removal}

We give the argument for any finite tree of compact polyhedral
pieces with the following properties. Adjacent pieces meet in
disjoint attachment disks, each a flat convex $(d-1)$-polytope.
Near each disk the two pieces lie strictly on opposite sides of
its plane off the disk. Nonadjacent pieces are disjoint. Choose one
point interior to the kernel of each piece so that adjacent points
see each other through the relative interior of their disk.
The kernel consists of the points seeing the entire piece by
segments inside it. Here use the box centres, the old vertices at
the junctions of half-tubes and caps, and a point on the last
open edge between its midpoint and $D$. The joining segments cross
the cuts along the old edges or from a box centre to a corner.

The union is a PL ball. With a terminal disk $D$ as above, the
comparison with a pyramid on $D$ can fix $D$ pointwise. If the
union lies inside a convex polytope $B$ and meets $\partial B$
only in $D$, in the relative interior of a facet, the closure of its
complement in $B$ is also a PL ball.

Root the tree at the terminal piece, or anywhere if there is no
terminal cut. Let a leaf $U$ with kernel point $a$ meet its parent
$P$ with kernel point $b$ along $F$. Continue the line from $b$
through $a$ slightly to a kernel point $a'$ still interior to the
kernel of $U$. The pyramid $V=\conv(\{a'\}\cup F)$ contains $a$
in its interior and meets $\partial U$ exactly in $F$. Indeed the
crossing is interior to $F$, and every open segment from an interior
kernel point to the piece is interior by varying that point in a ball.

Shrink $U$ onto $V$ by an ambient PL homeomorphism fixing $F$ and
the rest of the tree. For details, take a common simplicial fan from
$a$ refining the cones to the faces of both boundaries and respecting
$F$. Every ray exits each piece exactly once by the open segment
property. By barycentric subdivision the rays through $F$ in each
cone span a face. Extend the boundary radii of $U$ along the generating
rays by a factor $1+\xi$ except on $F$, and interpolate linearly on
each simplex. This outer shell avoids other pieces off $F$ for small
$\xi>0$. Indeed take the fan so fine that simplices touching $F$ are
in the neighbourhood of strict separation, where off-disk vertices
remain on the leaf side. The remaining closed simplices have positive
clearance. In $B$ the shell can also avoid $\partial B$.

On a simplicial cone with coordinates $s_i\ge0$ the shell has
inequalities
\[
                 \sum_i s_i/r_i\ge1,\qquad \sum_i s_i/R_i\le1
\]
for inner and outer radii $r_i,R_i$. Replacing the inner surface by
that of $V$ preserves incidences. On each coordinate face the two
planes meet precisely on the simplex spanned by the coincident
radial endpoints, exactly those in $F$. All other rays leave a
nonzero interval. Map matching barycentric subdivisions of the shells
and inner cones linearly, fixing the common outer surface and $F$,
and extend by the identity.

Absorb $V$ into $P$. Each $b'$ near $b$ sees $P$ and $[b',a']$
still crosses the relative interior of $F$. The two pyramids over
$F$ with these apices form a convex bipyramid, so $b'$ also sees
$V$. The other attachments are unchanged. Repeat to the root.
A compact polyhedron with an interior kernel point is a PL ball by the same
radial fan comparison with a simplex. To fix a convex disk on a
supporting plane, compare with a pyramid on that disk containing
the kernel point in its interior.

For removal, shrink the root by the shell construction relative to
$D$, with apex just beyond its kernel point along a ray from the
relative interior of $D$. The shell tapers to zero on $D$, fixing
$\partial B$. A point a little farther along this ray inside $B$
sees the closed complement of the pyramid. Indeed the pyramid lies
in the cone from the point over $D$, and each ray entering it
continues inside it to $D$ by convexity, then exits $B$. This holds
in a neighbourhood since the line through the apex still cuts the
relative interior of $D$. Radial comparison proves the assertion
and can fix a prescribed disk on the opposite facet of $B$.

\subsection{Combining the two signs}\label{sec:joint-signs}

Only the terminal geometry and scores now matter. Let $\Psi_1$
be the untruncated maximum after thickening, with $A$ the lifted
score of the terminal tube. It is the only possible positive
winner near the cut and equals $\Psi_1$ on that plane exactly on
$D$. Translate the family by $Je_1$, reverse its labels and write
$\Psi_2$ for its maximum. Choose a fixed $J$ large enough to
separate both objects and their test regions, here $J=200d$ since
the original thickening lies in $[-25,25]^d$ before rotation.
Work in
\[
            \mathcal B=[-J,T+J]\times[-J,J]^{d-1},\qquad s=x_1-T .
\]
Subtract $C$ so that $\Psi_2-C<A-1$ on $\mathcal B$. Adjoin the
positive score $A-Ls$ to this second family, choosing $L$ large
enough for it to lose to $\Psi_2-C$ when $s\ge J/3$. For
$0\le s\le J/3$ the reversed copy is already positive.
Add $Ks$ to the augmented family and combine it with the first.

For $K>L$ the first family wins at $s<0$. For $|s|\le1/(2L)$
the second maximum is $A+(K-L)s$. Take $K-L$ larger than all
first-coordinate slopes of $\Psi_1-A$ and sufficiently large that
\[
                     \Psi_1-A=(K-L)s
\]
is reached for every transverse $x'$ within both this interval and
the terminal slab, using the bounded maximum on $\mathcal B$.
Above the crossing the extra score alone beats the first family.
Solving the affine inequalities gives the crossing
$x_1=\Gamma(x')$ as a maximum of affine functions, with $\Gamma\ge T$
and equality precisely on $D$. Between $T$ and the crossing the
only possible first positive $A$ loses to the extra score for $s>0$.

Clip to $\mathcal B$ by adding the maximum of zero and a large
common multiple of each signed prism violation. Expand into pairwise
sums, retaining labels on sums with zero and assigning negative
labels to the rest. By the strict comparisons off the comparison
planes the positive closure is the first truncated ball joined at
$D$ to the closed complement of the translated truncated ball in
the convex polytope $B=\mathcal B\cap\{x_1\ge\Gamma(x')\}$.
The translated ball meets $\partial B$ only in $D+Je_1$ in the
relative interior of its right facet. By Section~\ref{sec:joint-removal}
both parts are PL equivalent relative to $D$ to pyramids on $D$.
Choose apices on opposite sides with their segment crossing the
relative interior of $D$, by affine maps fixing $D$. Their union
is a convex bipyramid.

\paragraph{Sizes and errors.}
All scores can use $O_d(\log m)$ bits per number. The gaps and
corner neighbourhoods in Lemma~\ref{lem:layers} admit inverse
polynomial scales, so polynomial slopes suffice for the crossings
and frame. Fixed-size determinants and averages of boundedly many
scores preserve short data. For the generic direction take
$(1-|u|^2,2u)/(1+|u|^2)$ on a small rational grid in $d-1$ variables.
Each forbidden tie excludes the zeros of a nonzero polynomial of
degree at most two, at most $2n^{d-2}$ points with $n$ choices per
coordinate by induction. Polynomial $n$ suffices. Reflection normal
to the sum of this vector and $e_1$, followed by negation, gives
rational orthogonal coordinates. The terminal plane and slab can
therefore have inverse polynomial slack.

The following estimate also applies to unions of polynomially many
such short polytopes. Choose cap sizes with inverse polynomial
clearance first. A forbidden closed intersection of cut pieces
either never occurs or has a positive minimum thickness $\tau$ by
linear optimization in $d+1$ variables, considering convex components
separately. Fixed-order determinants make each positive minimum at
least inverse polynomial. For a fixed basis each vertex of $P_f$
is affine in $\tau$ with polynomially bounded speed. Extrapolation
to zero is feasible for small inverse polynomial $\tau$, since a
nonzero violation there would exceed the possible change. By convexity
$P_f$ lies within $m^{O_d(1)}\tau$ of its old contact. Cover collars
by strips along facet planes and tubes by strips along planes through
their edges. The added volume is $m^{O_d(1)}\tau$ or less, hence can
be smaller than any prescribed inverse power. The slab width and
affine bounds permit polynomial $C,L,K$. Avoid new gradient
coincidences by choosing $L$, then $K$, then the clipping multiplier
each larger than twice all preceding gradient norms and enlarging
them as needed.

Clipping multiplies the score count by at most $2d+1$, so
$m=\lfloor c\sqrt q\rfloor$ for small fixed $c$ fits the budget.
Apply a fixed rational similarity placing $\mathcal B$ inside
$Q$. On each rotated test cube the rule differs from the boxes
of Lemma~\ref{lem:layers}, with the respective sign convention,
by $o(1)$ volume. The two cubes have fixed positive volume and
similarities preserve power comparisons and closed-cell membership
upon scaling weights by the square of the ratio. For sufficiently
small $c_d$ the lemma therefore applies to the same competitor
on both cubes. Since $m^2\asymp q$ and $m^{d+1}\asymp q^{(d+1)/2}$,
this proves Theorem~\ref{thm:ball}.\qed

\section{The precision of the sites}\label{sec:grid}

Fix the coordinate axes before specifying the partition. We first
require the sites to lie in a common translate of $h\mathbb Z^d$,
where the translation can depend on the partition. Write $G(h)$ for
the worst minimum count in this model at error $\epsilon$ and zero
margin. In these estimates put $p_0=\min(q,1/t)$ and
$\Delta=\max(t^3,\gamma)$.
The lower bounds below hold for large $q$ and
$0<\epsilon\le\epsilon_d$. They use binary power rules with bounded
positive sets, and allow arbitrary site labels and locations subject
to the stated arithmetic restrictions.

\begin{theorem}\label{thm:grid}
For $h>C_dw$ one has $G(h)=\infty$. For all $h>0$,
\begin{equation}\label{eq:grid-one}
   G(h)\gtrsim q p_0^{d-2}
               \max\{p_0,\min(h,w)/w^2\}.
\end{equation}
Both conclusions hold even if only the first coordinates are
restricted, and distinct values of that coordinate need only be
separated by at least $h$. Conversely, for $0<\epsilon<1/2$ and $0<h\le c_dw$,
\[
               G(h)\lesssim q\max\{1/t,h/w^2\}^{d-1}.
\]
For large $q$ and $0<\epsilon\le\epsilon_d$, the two-dimensional
bounds agree for $\epsilon\ge1/q$, and
also for $\epsilon<1/q$ when $h\ge t^3$, within this feasible range.
For $1/q\le\epsilon\le\epsilon_d$ and $0\le\gamma\le c_dw$,
a count of at most $Cq(\Delta/w^2)^{d-1}$ at margin $\gamma$
requires $h\lesssim_{d,C}\Delta$ in the worst case, even on the
first coordinate alone. A common mesh $c'_d\Delta$ suffices at this
order of count on all coordinates.
\end{theorem}

At zero margin and $1/q\le\epsilon\le\epsilon_d$ this gives
$\tfrac32\log_2(q/\epsilon)+O_{d,C}(1)$ fractional bits on a common
binary grid at optimal order, for sufficiently large count allowance
$C$. The upper bounds follow by rounding the sites of
Section~\ref{sec:flow}. For prescribed $h$ ask first for gap
$2\sqrt d\,h$ and round to the nearest grid points. Decrease $c_d$
so the sites stay in their own bodies. For the prescribed margin
use the slack in the last paragraph of that section.

\subsection{Locating the winners of both colours}

We modify the layers of Lemma~\ref{lem:layers} to constrain the
middle, negative winner as well as the two positive ones.
Use a testing cube $[-R,R]^d$, $R=100d$, mapped by translation
and division by $2R$ to $Q$. In an orthonormal frame with last
axis $n$, transverse axes $v_i$ and height $z$, take
\[
 \begin{gathered}
 m=\lfloor q/C_0\rfloor,\quad
 p=\min(m,\lfloor\sqrt{m/\epsilon}\rfloor),\quad L=\lfloor m/p\rfloor,\\
 T=A\epsilon,\qquad H=\frac{T}{dL},\qquad b=\frac H{2p},\qquad u=\frac1{4p}.
 \end{gathered}
\]
Choose $C_0$ large enough for the scores below, then $A$ large,
then $\epsilon_d$ sufficiently small that $T\le1$. We have
$p\asymp p_0$, $Lp\asymp q$, $b\asymp w$, $Hp\lesssim1$ and
$T/b\asymp q$.

In $[0,1]^{d-1}\times[0,T]$ stack $L$ cycles of $d$ layers of
height $H$. In layer zero alternate signs in height at spacing $b$,
and in layer $i$, $1\le i<d$, along $v_i$ at spacing $u$.
Start with positive signs and use a negative exterior. Trim each
positive box slightly on all sides, losing at most $\epsilon$ volume
in total. As in Lemma~\ref{lem:layers}, compare nearest layer
centres and then nearest stripe centres, adding a small positive
multiple of the second affine score to the first. The trimmed boxes
have strict gaps by compactness, so Lemma~\ref{lem:facets} gives
$O_d(Lp)$ scores.

For an ordinary rule meeting the specified accuracy, the error
volume against the untrimmed signs in the testing cube is at most
$((2R)^d+1)\epsilon$, with required margin $2R\gamma$.
We ignore null ties. At positive queries $x$ in the central half
in height of a layer, except on volume $O_d(\epsilon)$ the winner
$S$ is correct and satisfies
\begin{equation}\label{eq:grid-motion}
  |S_z-x_z|\le C_1 H,\qquad
  \begin{cases}
   |S_z-x_z|\le2b &\text{in layer zero},\\
   |(S-x)\cdot v_i|\le100 C_1u &\text{in layer }i>0 ,
  \end{cases}
\end{equation}
where $C_1=100d$. Indeed apply the displacement argument in
Lemma~\ref{lem:layers} with $(h,s,u)$ replaced by $(H,b,u)$.
All ordinary generators are contained, $b<H/4$, and the prism
$[-5,6]^{d-1}\times[-5T,6T]$ in the rotated frame lies in the
test cube.

For heights in positive stripes in the central quarter of layer zero
call $x$ successful if the strict winners $P,U,V$ at
$x,x+bn,x+2bn$ have the required margins and signs
$+,-,+$, with both positive heights satisfying
\eqref{eq:grid-motion}. Failures cost $O_d(\epsilon)$ by translation.
The three-query calculation of Section~\ref{sec:margin} gives
\begin{equation}\label{eq:grid-triple}
   \begin{gathered}
   z-2b\le P_z<U_z<V_z\le z+4b,\\
   0<|x-U|^2-|x-P|^2\le 2b(U_z-P_z)\le12b^2.
   \end{gathered}
\end{equation}
If $n$ is the first coordinate axis and distinct first
coordinates are separated by $\ell=2Rh$, the strict height
inequalities already force $\ell\le6b$. This proves the
impossibility assertion.

Now take transverse coordinates in $[1/4,3/4]$ in positive stripes
of their respective layers. These restrictions leave volume
$\gtrsim T$ before the failure charges. Also require
\eqref{eq:grid-motion} at the positive translates $x+iHn\pm2u v_i$.
This still leaves a set of successful points of volume $\gtrsim T$,
called anchors, by the choice of $A$. Write $W^\pm$ for the two
probe winners for index $i$. For $S=P,U$ and $s'=0,b$ respectively,
\[
       \pm2u(W^\pm-S)\cdot v_i+(iH-s')(W^\pm_z-S_z)\ge0.
\]
Since $H^2/u\lesssim1/p$, this confines both winners. In fact,
putting $B=\min(1/p,w^2/\gamma)$ with the second term omitted at zero,
\begin{equation}\label{eq:grid-pins}
        |(P-x)\cdot v_i|+|(U-x)\cdot v_i|\lesssim B .
\end{equation}
The second term in the minimum follows by dividing
\eqref{eq:grid-triple} by the distance gap $>2R\gamma$.
In particular one $P$ accounts for volume $O_d(bB^{d-1})$.

\subsection{A tilted stack}
Take $\tau=\min(1,\ell/b)/100$ and make $n,v_1$ the normalizations
of $\tau e_1+e_d,e_1-\tau e_d$, respectively, leaving the other
axes unchanged. For $Z=U-P$,
\[
     |Z\cdot v_1|=|\sqrt{1+\tau^2}\, Z\cdot e_1-\tau Z_z|
                      \ge\tau Z_z .
\]
Indeed $Z\cdot e_1$ is zero or has modulus at least $\ell$,
and $2\tau Z_z\le12\tau b<\ell$.

Fix $z$ and the coordinates along $v_2,\ldots,v_{d-1}$. List the
sites of height in $[z-3b,z+5b]$ satisfying the corresponding
$d-2$ bounds in \eqref{eq:grid-pins}. If the list has length $k$,
its nearest sites on this line parallel to $v_1$ and on the line
raised by $bn$ give $O(k)$ common intervals when $k>0$. Indeed
each site wins an interval on each line by convexity, with fixed
priority for identical restrictions. Both winners at every anchor
are preserved. On an interval with pair $P,U$ the squared-distance
difference must change sign across the step $bn$, confining
successful positions to length at most $b Z_z/|Z\cdot v_1|\le b/\tau$.
Each site occurs in lists on measure $O_d(bB^{d-2})$. Integration
and the preceding volume per $P$ give, for $N$ sites,
\[
 T\lesssim N b^2 B^{d-2}/\tau,\qquad
 N\gtrsim q B^{2-d}\max\{1/B,\min(h,w)/w^2\}.
\]
This proves \eqref{eq:grid-one}. For $\epsilon\ge1/q$ we have
$B\asymp w^2/\Delta$, so the stated count forces
$\min(h,w)\lesssim_{d,C}\Delta$. If $h\ge w$ use also $h\lesssim w$
from the axial test on the separate untilted target. This proves
Theorem~\ref{thm:grid}.

\subsection{Several independent lattice directions}

At coarse meshes all $d$ coordinates matter. We give a quantitative
bound for the intervening scales as well. Set $\kappa=\min(1,h/w)$
and, for $1\le j<d$, define
\[
 a_1=0,\quad B_j=\sum_{i=1}^j(1+a_i),\qquad
 a_{j+1}=\frac{(d-1)B_j+j}{d-j},\quad
 E_j=2B_j-j+\frac jd a_{j+1}.
\]

\begin{theorem}\label{thm:rank}
For a common translated lattice, large $q$ and
$0<\epsilon\le\epsilon_d$,
\[
   G(h)\gtrsim q\max_{0\le j<d}
        p_0^{d-1-j}w^{-j}\kappa^{E_j},\qquad E_0=0 .
\]
For each fixed $\kappa_0>0$ this gives
$G(h)\asymp_{d,\kappa_0}q w^{1-d}$ when
$\kappa_0w\le h\le c_dw$. One target forces this lower bound
simultaneously for all $h\ge\kappa_0w$.
\end{theorem}

For instance $E_2=11$ in dimension three. The one-coordinate test
gives the better power $1$ at rank one. The full tradeoff for
intermediate mesh sizes in dimensions above two remains undetermined.

\begin{proof}
We use the anchors above at zero margin. Near a typical anchor we
will find $j$ independent lattice differences between winners. The
slacks of the corresponding comparisons bound the volume of the
winning cell.

\paragraph{Variation of the winner.}
Prescribe at most $d$ radii $b\le r\le1/(100d)$. We can keep
anchors of volume $\gtrsim T$ where, at every prescribed radius,
at least nine tenths of the transverse $r$-ball is successful and
each winner $S$ of each successful triple there satisfies
\begin{equation}\label{eq:grid-local}
        |S-P|\lesssim r,\qquad |(S-P)\cdot n|\le8b .
\end{equation}
Indeed the mean failure volume integrated over anchors is
$O_d(\epsilon)$ by averaging translates, so Markov's inequality
gives the first assertion for large $A$. The axial bound follows
from \eqref{eq:grid-triple}.

A bounded winning site exists by \eqref{eq:grid-motion} and the
departure test, so all ordinary winners in the enlarged transverse
cube $[-1,2]^{d-1}$ at these heights are bounded by distance
comparison. On each line along $v_i$ the $v_i$ component of the
winner is nondecreasing. Its one-sided increments over length $Kr$,
$K=10d$, integrate to $O_d(Kr)$ on the unit interval by cancellation
at the ends. Integrate over all other coordinates and the allowable
heights before restricting to anchors. By Markov's inequality, after
a loss as small a fraction of $T$ as desired, all these increments
at $x$ are at most $Dr$ for a fixed large $D$.

Subtract the affine function of $P$ from
$\max_S(S\cdot y-|S|^2/2)$. At $x\pm Kr v_i$ the resulting
nonnegative convex function is at most $DKr^2$ by its supporting
plane there and its zero value at $x$. The supporting plane from
$S$ at a nearby winning query, within $r$ transversely and $2b$
axially, therefore gives
\[
 Kr|(S-P)\cdot v_i|
    \le DKr^2+r|\Pi_{n^\perp}(S-P)|+16b^2 .
\]
Taking a largest component proves \eqref{eq:grid-local}, uniformly
in the radii and frame.

\paragraph{Choice of normal.}
Take $r_i=A_i b\kappa^{-a_i}$, $A_1=1$, choosing the other
constants successively. At scale $r_i$ the integer row
$v=(S-P)/\ell$, $\ell=2Rh\gtrsim\kappa b$, satisfies
\[
        |v|\le K_i=C_d A_i\kappa^{-1-a_i},
        \qquad |v\cdot n|\le C_d/\kappa .
\]
For every independent list of $j$ such rows, one per scale, write
$V$ for its span and $W$ for its $j$-dimensional parallelepiped
volume. We can arrange simultaneously that
\begin{equation}\label{eq:grid-avoid}
 \dist(n,V)\ge\nu_j=c_j\kappa^{a_{j+1}},\qquad
 W\dist(n,V)\gtrsim\nu_j^{j/d}.
\end{equation}

First, summing over independent lists subject only to the length
bounds gives
\[
                  \sum W^{-1}\lesssim\prod_{i\le j}K_i^{d-1}.
\]
To append row $i$ to a prefix of rank $k=i-1\le d-2$, divide its
weight by the new row's distance $z$ from the prefix span. For
dyadic $1\le D'\le K_i$, at most $O_d(K_i^k(D')^{d-k})$ rows
have $D'\le z<2D'$, by enclosing their disjoint unit cubes in
an enlarged tube. Summing after division by $D'$ costs
$O_d(K_i^{d-1})$. Below unit distance there are $O_d(K_i^k)$
rows, with $1/z\le\prod_{l<i}K_l\lesssim K_i$ by integrality of
the nonzero minors and the recurrence for $a_i$. This proves
the sum by induction.

For a uniform unit normal the probability that a fixed list meets
all axial bounds and has $\dist(n,V)<\nu_j$ is
$O_d(\nu_j^{d-j}\kappa^{-j}/W)$. Indeed the radial cone in the
unit ball has perpendicular radius at most $\nu_j$ and projection
on $V$ confined by the row inequalities to volume
$O_d(\kappa^{-j}/W)$. The sum just proved and the definition of
$a_{j+1}$ allow us to make the excluded probability below $1/(4d)$
by choosing $c_j$ small after $A_1,\ldots,A_j$. Next choose
$A_{j+1}$ large so that $r_{j+1}\ge100d b/\nu_j$ and the radii
increase.

The second bound in \eqref{eq:grid-avoid} follows at once for
$W\ge\nu_j^{-(d-j)/d}$. Otherwise there is a nonzero integer
$u'\perp V$ of length $O_d(W^{1/(d-j)})$. Indeed choose $j$ columns
of the row matrix $F$ forming a matrix $F_0$ of largest absolute
determinant. Cramer's rule bounds every entry of $F_0^{-1}F$ by one
in modulus. The images
under $F$ of the integer points of $[0,D']^d$ are in
$F_0[-dD',dD']^j$, with at most $O_d(|\det F_0|(D')^j)$ possible
integer values for $D'\ge1$. Each half-open fundamental
parallelepiped of $F_0\mathbb Z^j$ contains $|\det F_0|$ integer
points, one per coset, as also follows by averaging over unit
translations. Take $D'$ a large constant times $W^{1/(d-j)}$
and subtract two inputs with equal image, using $|\det F_0|\le W$.

For all nonzero integer $u'$ of length at most $C_d\nu_j^{-1/d}$
exclude
\[
     \dist(n,(u')^\perp)<c'\nu_j^{j/d}|u'|^{-(d-j)} .
\]
The spherical band probabilities at dyadic lengths $D'$ sum to
$O_d(c'\nu_j^{j/d}\sum (D')^j)=O_d(c')$. Keep this below
$1/(4d)$ at each rank. The short perpendicular vector just found
now proves the second inequality. The union of all exclusions
leaves a normal satisfying \eqref{eq:grid-avoid}.

\paragraph{Forcing independent rows.}
Suppose first that $r_j\le1/(100d)$. Use the simultaneous local
estimates for $r_1,\ldots,r_j$. Start with $L_1=U-P$ from the
anchor's middle winner. Given $i<j$ independent differences
$L_1,\ldots,L_i$ spanning $V$, take
\[
              a'=\frac{b\Pi_{V^\perp}n}{|\Pi_{V^\perp}n|^2}
                       =bn+v',\qquad v'\perp n .
\]
By \eqref{eq:grid-avoid}, $|v'|\le r_{i+1}/(100d)$. The next
transverse ball and its translate by $v'$ overlap in at least
$(1-1/(100d))^{d-1}$ of their volume. Thus two successful points
there differ by $v'$. The positive winner at the first and the
negative winner at the second raised by $bn$ win strictly at queries
differing by $a'$. If both displacements from $P$ lay in $V$, their
affine comparison would be constant across this step. Take one
outside $V$ as $L_{i+1}$. This gives $L_i=S_i-P$ with
$|L_i|\lesssim r_i$ for every $i\le j$.

\paragraph{Volume from one anchor.}
Clip each closed ordinary cell of $P$ to the working prism and
the height and transverse bounds on $x-P$ in
\eqref{eq:grid-triple} and \eqref{eq:grid-pins}. Denote the result
by $K_P$. These sets have disjoint interiors and total volume at
most $T$. Ignore null sets and shrink each by factor $1-\lambda$
about its centroid $c_P$. The loss is at most $d\lambda T$, so for
small fixed $\lambda$ the shrunk sets still contain anchors of
total volume $\gtrsim T$. Choose one such anchor $x$ per contributing
cell. Each slack $f_i(y)=|L_i|^2/2-L_i\cdot(y-P)$ is nonnegative on $K_P$ and nonpositive at a winning query of $S_i$
within $3r_i$ of $x$. Thus $f_i(x)\lesssim r_i^2$. Moreover,
\[
       \sup_{K_P} f_i\le2^{d+1} f_i(c_P)
                  \le 2^{d+1} f_i(x)/\lambda .
\]
Indeed the half-size copy about a maximizer has values at least
half the maximum, and $f_i(c_P)$ is the average. The second
inequality uses the shrinkage. Hence one anchor bounds the width
of the whole clipped cell in each row's scalar product.

Complete $L_1,\ldots,L_j,n$ to a square matrix with orthonormal
rows on their common perpendicular space. Its absolute determinant
is $\ell^jW\dist(n,V)$ for the integer rows $L_i/\ell$.
The remaining widths are $O_d(1/p)$, giving
\[
 |K_P|\lesssim
   \frac{p^{-(d-1-j)}b\prod_{i\le j} r_i^2}
        {\ell^j W\dist(n,V)}
 \lesssim p^{-(d-1-j)}b^{j+1}\kappa^{-E_j}.
\]
Divide the retained volume by this bound. If $r_j$ is too large,
then $b\gtrsim\kappa^{a_j}$ and $E_j-E_{j-1}\ge a_j$, so the
$j$th count term is bounded by a constant times the previous
one. The initial term follows from \eqref{eq:grid-pins}.
For the simultaneous coarse assertion fix
$\kappa=\min(1,\kappa_0)$ in the frame choice. The only lattice
requirement used is $\ell\gtrsim\kappa b$, and the last radius is
small for large $q$. The upper bound follows from
Theorem~\ref{thm:grid}.
\end{proof}

For fixed $\kappa_0$ one may use rational input of
$O_{d,\kappa_0}(\log(2q/\epsilon))$ bits per coefficient in the
coarse example. Indeed only finitely many integer lists satisfy
the length bounds. Choose a rational orthonormal frame whose last
axis avoids all their proper spans, using a reflection with a
rational normal. To see that this works successively, start with
an axis outside every proper rational span, for example the
normalization of $(1,\xi,\ldots,\xi^{d-1})$, $\xi=2^{1/d}$,
by Eisenstein's criterion. At each rank use half the minimum
distance to the finitely many possible spans to choose the next
radius. Approximate the axis only after the last choice. The
determinants in the cell estimate then have the required lower
bounds with constants depending on $d,\kappa_0$. Round $T$ up
to a dyadic power within a factor two, taking $\epsilon_d$ smaller
if necessary. Trimming widths, stripe multipliers and companion
coefficients may all be inverse polynomial in $q/\epsilon$, since
successive centre gaps are at least a constant times $w$.

\subsection{A different denominator for each coordinate}

\begin{theorem}\label{thm:denom}
For $0<\epsilon<1/2$ and $0\le\gamma\le c_d w$, the count
in \eqref{eq:cost} is attainable with true labels and rational
coordinates of reduced denominators at most
\[
             O_d\big(\min\{\Delta^{-1},
                              \epsilon^{-1}\Delta^{-1/2}\}\big).
\]
For large $q$, $1/q\le\epsilon\le\epsilon_d$ and the same margin
range, a uniform ceiling on the denominators at count
$Cq(\Delta/w^2)^{d-1}$ must be at least
$c_{d,C}\Delta^{-1/2}$. In particular for fixed small $\epsilon$
and zero margin the optimal largest denominator takes
$\tfrac34\log_2(q/\epsilon)+O_{d,\epsilon,C}(1)$ bits at this
order of count for sufficiently large $C$.
\end{theorem}

\begin{proof}
Distinct reduced fractions with denominators at most $D$ have
spacing at least $D^{-2}$. Apply Theorem~\ref{thm:grid} with this
spacing, fixing $D$ before choosing the target. The same height
test gives $D\gtrsim w^{-1/2}$ even with unlimited sites. The
upper bound $\lesssim\Delta^{-1}$ follows from the dyadic rounding
in Section~\ref{sec:flow}.

For the other upper bound use that section before rounding, at
error $\epsilon/2$, reducing the margin ceiling if necessary.
The scales there satisfy $\rho\asymp w$, $s\asymp w^2/\Delta$,
$4\rho\le s$. Translate every site and every retained query by
one vector uniform in $[-c\rho,c\rho]^d$. For sufficiently small
$c$ they stay in their respective bodies, preserving the measure
of the retained set. Put
\[
       D=\left\lceil K\frac{\sqrt s}{\rho\epsilon}\right\rceil,
       \qquad u_0=c'\rho^2/s
\]
with $K$ large and $c'$ small. Keep a copy of each translated site
rounded within $u_0$ per coordinate if possible with denominator
ceiling $D$. For every interior-net site of original depth $r$
also keep a copy rounded within $r/(100\sqrt d)$ per coordinate
when possible. All copies remain in their bodies.

For $\delta(x)<s/2$ it suffices that a fixed nearest site survive
the first rounding. Its original distance is at most $s/50$,
the original gap is $\gtrsim\rho^2/s$ and at least $4\gamma$,
and wrong copies of the second kind are at depth at least $.95s/2$.
For $\delta(x)\ge s/2$ fix a net site within $\delta(x)/4$.
Its depth $r$ lies between $3\delta(x)/4$ and $5\delta(x)/4$.
Its second copy, if present, is within $.27\delta(x)$ of the
translated query, whereas a wrong site is at least $.95\delta(x)$
away. Fix choices measurably by priority throughout.

A number $\xi$ failing accuracy $\sigma$ lies within $1/(aD)$
of a reduced fraction of denominator $a<1/(D\sigma)$.
Indeed two of $0,\xi,\ldots,D\xi$ have fractional parts within
$1/D$. For dyadic $A\le a<2A$ the candidate fractions have spacing
at least $1/(4A^2)$ and number $O(A^2)$ in a bounded interval.
Write $l=1/(AD)$. For a failed net copy the original query
coordinate is within $O_d(l)$ of such a fraction, since
$r\lesssim l$ and $r\ge s/2$. This also holds for first copies
at shallow queries when $l>s$. Together these ranges cost
$O_d(\sum_{A\lesssim1/(Ds)} A/D)=O_d(1/(D^2s))$ in volume.

For shallow queries and $l\le s$, first take $A\le s^{-1/2}$.
A possible failure puts the original query coordinate within
$O_d(s)$ of a fraction, costing $O_d(A^2s)$ in volume. For each
fixed query only boundedly many such fractions matter by spacing,
and the probability is $O_d(l/\rho)$. For $A>s^{-1/2}$ we have
$l\le\sqrt s/D\le\rho$. At most $O_d(1+A^2\rho)$ bands can meet
the translation interval, giving probability
$O_d(1/(AD\rho)+A/D)$. Summing these dyadic bounds up to
$1/(Du_0)$ and over coordinates, the total expected loss is
\[
   O_d\left(\frac1{D^2s}+\frac{\sqrt s}{D\rho}+\frac1{D^2u_0}\right)
       = O_d(\epsilon/K+\epsilon^2/K^2).
\]
Some translation thus loses at most $\epsilon/2$ while the count
at most doubles. Since $D\asymp\epsilon^{-1}\Delta^{-1/2}$,
this proves the theorem. The sharp dependence for shrinking
$\epsilon$ remains open.
\end{proof}

\section{A finite construction for rational input}\label{sec:algorithm}

\begin{theorem}\label{thm:algorithm}
For fixed $d$, given a list of $q$ rational power scores or a
partition into $q$ full-dimensional polytopes specified by rational inequalities,
with labels, and rational parameters $0<\epsilon<1/2$ and
$0\le\gamma\le c_dw$, one can deterministically construct a rule
on $Q$ as in \eqref{eq:cost}
in time polynomial in the input bit length and $1/\epsilon$.
It has true labels and uses a dyadic grid of spacing $\asymp t^3$.
At $\gamma=0$ a finer dyadic grid of spacing $\asymp t^4$ also
gives $D_-^2-D_+^2\gtrsim w^2$ on volume at least $1-\epsilon$,
using $O_d(\log(2q/\epsilon))$ bits per coordinate.
\end{theorem}

\begin{proof}
We replace the integral curves of Section~\ref{sec:flow} by
polygonal paths. We shall control their transverse drift directly
by \eqref{eq:flow11}, even over long arclengths. This avoids
having to approximate a particular trajectory to high accuracy.
We sample the paths at rational points and verify the final error
bound by computing volumes of rational polytopes.

\paragraph{Scales and choices of sectors.}
Recall $\Delta=\max(t^3,\gamma)$. Take the fixed construction
constants rational, choosing $M$ large enough for the estimates
below. Choose $c_1>0$ small with $c_1<\min(a/10,1/(16M))$, put
$\rho=2M c_1^2 w$ and take $s$ dyadic within a factor two below
$\min(c_1 t,c_2\rho^2/\gamma)$, omitting the second term at zero.
Choose $c_2$ small for the final gap and then the margin ceiling
small. This gives
\[
  8\rho\le c_1t,\qquad 4\rho\le s,\qquad Ms^2\le\rho,\qquad
  s\asymp w^2/\Delta .
\]
In \eqref{eq:flow4} and \eqref{eq:flow6} replace the exponential
by $f(D)=(1+D/(Ms))^{-2}$ and impose the additional floor
$\alpha\ge s$, choosing minimizers before clipping. The cost of
the depth test follows from
\[
 \int_F Ms f(D_F(y))\,dy
    =\int_0^\infty 2(1+r/(Ms))^{-3}
                       \mathcal H^{d-1}\{D_F\le r\}\,dr
    \lesssim M^2s^2 p_F
\]
by \eqref{eq:flow2}. Adding the cost of $\delta<\rho$ and averaging
the sector loss over shifts gives an expected loss of at most
$C_d q(M^2s^2+\rho)\le C_d(M^2+2M)c_1^2\epsilon<\epsilon/2$.
Thus the good shifts have positive measure. The retained
feet have clearance at least $Ms(\sqrt M-1)$. The logarithmic
derivative of $f$ has modulus at most $2/(Ms)$, a minimizing disk
at small $\alpha$ has radius at least $Ms(\alpha^{-1/2}-1)$,
and $\alpha$ is $3/(Ms)$-Lipschitz. Choose a rational $a_*$ so
small that the disk has radius at least $8Ms$ for $\alpha\le2a_*$.
On $B_p(r)$ the term $f$ for the minimizing facet at $p$ grows by
a factor at most $e^{2r/M}$, and the other term increases by at most
$r\alpha(p)/M$. These bounds survive clipping, so at $z\in B_p(r)$
we have $\alpha(z)\le(1+Cr)\alpha(p)$. Both feet of $z$ on the
minimizing planes for $p$ and $z$ then have clearance at least
$5Ms$ and separation $O(Ms\alpha(p))$. Apply \eqref{eq:flow3} and
reverse the comparison to obtain \eqref{eq:flow7}. The floor also
respects the upper bound used for \eqref{eq:flow13}, since
$\delta\ge\rho\ge Ms^2$. The clock now satisfies
$|d\alpha^2/dT|\le6$.

Merge identical scores by priority and discard scores never strictly
greatest in $Q$. This changes no volume, as distinct scores tie only
on null sets. Use the full-dimensional cells clipped to $Q$.
Enumerate vertices by independent active equalities and use rank
and incidence tests to find genuine facets and their relative
inequalities. All projector entries are rational. For each entry
try a rational shift in every interval between consecutive residues
modulo the fixed rational sector mesh, including the wrap interval.
Their products give polynomially many assignments since $d$ is
fixed. The grouping of normals is constant on each product of open
intervals, up to relabelling sectors across the wrap. The union
of these products has full measure. Thus at least
one assignment has the required loss bound. For each assignment
take a facet normal as the reference direction of each occupied
sector, signing all normals towards it. Construct a rule using all
occupied sectors and select by the volume check below.

\paragraph{Computing the field.}
Use a dyadic step $h_0\asymp s^4$ with sufficiently small coefficient.
For the boxes of Section~\ref{sec:flow} use candidate centres on
this lattice in $[-2,3]^d$ with $\alpha\le a_*$. Keep a centre
unless it belongs to an earlier retained $B_{p_i}(E\lambda)$.
The boxes of parameter $\lambda$ are disjoint by the containment
argument there. Those of parameter $2E\lambda$ cover
$\{\alpha<a_*/2\}$, since this sublevel lies within $Ms$ of $Q$
and mesh errors are much smaller than the minimum half-thickness
$\lambda s^2$. Those of parameter $4E\lambda$ have bounded overlap.
Reduce $\lambda$ if necessary. Interpolate each cutoff from one
to zero by $1-3v^2+2v^3$ on the transition interval rescaled to
$0\le v\le1$ in each squared coordinate, multiplying the radial
and axial factors. The normalized field $e$ is $C^1$ and satisfies
\eqref{eq:flow8}--\eqref{eq:flow9} on the needed sublevel.

At rational points evaluate the minimum relative normalized slacks
and the facet candidates by pairwise comparisons. Discard zero
cutoffs individually before forming any sum. Each expression
has bounded algebraic degree, since only boundedly many arithmetic
operations and square roots are needed per candidate and only
boundedly many nonzero cutoffs enter any sum. Signs and dyadic
approximations cost polynomial bit time. For example form integer
annihilating polynomials recursively using pairwise sums or products
of roots, removing zero roots before inversion. Degrees stay bounded
and coefficient bit lengths polynomial. For a square root
one may substitute $X^2$ into the polynomial for the radicand.
After removing powers of $X$, any root $z$ of the resulting
polynomial $\sum_{j=0}^m a_j X^j$ with $|z|\le1$ satisfies
$|a_0|\le|z|\sum_{j>0}|a_j|$. Thus for operand bit length $B'$ a
nonzero result of any comparison is separated from zero by
$2^{-\operatorname{poly}(B')}$. Evaluate with intervals narrower
than half this bound, using bisection for nonnegative square roots.
An interval containing zero then certifies equality. The same
bounds for nonzero divisors and the bounded depth of the expressions
require only polynomially many guard bits. Round afresh at each
path step.

\paragraph{Paths and transverse comparison.}
At rational $p$ let $d_p,A_p$ approximate $e(p),\alpha(p)$ within
$h_0^2$ on a common fine dyadic grid. From every point of the
$h_0$-lattice with $\alpha\le a$, including points discarded in
the box selection, use the two recursions
\[
     p_{i+1}=p_i\pm h_0d_{p_i},\qquad
     T_{i+1}=T_i+h_0 A_{p_i}/s .
\]
Use the first vertex reaching each of the clock lengths
$b=\beta/20,\beta$ of Section~\ref{sec:flow}, restarting the clock
for extensions. Each duration takes $O_d(1/h_0)$ steps since
$A_p\ge s/2$. On an edge of length $h_0(1+O(h_0^2))$ the change
in $\alpha$ is $O_d(h_0/s)$. Thus the arclength clock of this edge is
\[
   \frac1s\int_{[p_i,p_{i+1}]}\alpha\,d\ell
     =\frac{h_0 A_{p_i}}s\big(1+O_d(h_0/s^2)\big).
\]
The computed overshoot is at most $2h_0/s$. Choose the coefficient
in $h_0$ small enough that each actual duration is within one
percent of its target. Since $|d\alpha^2/dT|\le6$ for the actual
clock, the path stays in the field domain for $\beta\ll a^2$.
Orient each polygon in the positive sector direction. On either
side of a vertex the unit tangent differs from $e$ by
$O_d(h_0/s)\le\nu\alpha$ with $\nu\ll\eta$, by \eqref{eq:flow8}
and $\alpha\ge s$. For comparison only, extend the polygons by
integral curves to the $20\beta$ window.

In \eqref{eq:flow10}--\eqref{eq:flow11} take $\kappa$ equal to
the present $\nu$ and use $\delta_0$ for the separation multiplier
there. From distance at most $\delta_0s$, $\eta\le\delta_0\le100\eta$,
the initial transverse match has offset at most $3\delta_0s$.
By \eqref{eq:flow11} this changes by at most
$(3\delta_0+\nu)s(e^{6C_1\beta}-1)<\delta_0s$ in the transported
frame. Thus the match stays within $4\delta_0s$ over $6\beta$,
with clock increments comparable within a factor two. Use
$\delta_0=\eta$ for closer starts.

\paragraph{Attachments and multiplicity.}
Greedily retain disjoint closed $\eta s$-tubes about the two-sided
short paths of clock length $b$ in either sense, then install
the main paths of length $\beta$ in either sense at those centres.
Test segment distances by minimizing squared distance on the
edges of the parameter square and at interior stationary points. Each $y$ with
$\alpha(y)\le .8a$ lies within $9\eta s$ of an installed main arc
at absolute actual clock below $4.5b$. Indeed its nearest lattice
centre qualifies. If discarded, compare from two short paths
within $2\eta s$ back to that centre. The other clock uses at most
$1.01b+4\eta+2.02b$, and the lattice displacement costs less than
$\eta s$.

Extend a main endpoint with $\alpha<a/2$ by another $\beta$ to
$y=p_N$, where $\alpha(y)^2\le a^2/4+6.06\beta<(.8a)^2$.
Find a rational point $z$ interior to a main polygon with $(z-y)\cdot d_y=0$ and $|z-y|\le20\eta s$
by scanning segments. Indeed from the covering point the projection
speed exceeds $.99$, so an extra $10\eta s$ of arclength suffices,
since $4.5b+10\eta<.99\beta$. Starting with $w_N=z-y$, project
$w_{i+1}$ backwards onto $d_{p_i}^\perp$ and round to $w_i$ within
$h_0^2$. Use the connector vertices
\[
                        p_i+(T_i/T_N)w_i .
\]
They join the prescribed endpoints exactly. Since
$Nh_0^2=O_d(h_0)$, we have $|w_i|\le21\eta s$. Also
$w_{i+1}-w_i=c_i d_{p_i}+O(h_0^2)$ with $|c_i|\lesssim\eta h_0$
since $w_{i+1}\cdot d_{p_{i+1}}=O(h_0^2)$ and successive
directions differ by $O_d(h_0/s)$. Thus a connector step is
\[
 \left(\pm h_0+\frac{T_i}{T_N}c_i\right)d_{p_i}
      +\frac{h_0 A_{p_i}}{sT_N}w_{i+1}+O(h_0^2).
\]
The second term has size $O_d((\eta/\beta)\alpha(p_i)h_0)$.
The step has length between $.9h_0$ and $1.1h_0$ and angular error
$O_d(\alpha(p_i))$ relative to the line of $e(p_i)$. The displacement
from $p_i$ to the corresponding connector vertex is transverse up
to $O(h_0^2)$, so apply \eqref{eq:flow9} to the transverse part.
The remaining displacement and the travel along the edge change
$e$ and $\alpha$ by $O_d(h_0/s)\ll s\le\alpha$. This proves the
angular bound at each actual point of the connector, with absolute
projection speed above $.9$. At the attachment, either direction
on the main polygon is available. Hence at $\alpha<a/3$ one can
continue with either sign of projection, including at junctions.

For multiplicity, an installed arc meeting $B(x,\eta s)$ has its
underlying path within $22\eta s$ at clock at most $2.02\beta$,
since the connector displacement is at most $21\eta s$ also
between vertices by linear interpolation. In particular
$\alpha(x)<2a$ by the clock and Lipschitz bounds. Comparison back to its centre against the integral curve through
$x$ gives distance at most $88\eta s$ at reference clock at most
$4.04\beta+44\eta<4.5\beta$. As in Section~\ref{sec:flow} the
nearest reference point on $[-5\beta,5\beta]$ is interior. Bin its
clock at width $b/10$ and the transported offsets at diameter
$\eta s/4$. Two centres in one bin contradict short-tube
disjointness since the offset change is at most
$(88\eta+\nu)s(e^{Cb/10}-1)<\eta s/4$, with actual clock used
at most $b/5$. This bounds the number of incident polygons, also in a $2s$-ball
by a bounded cover. Group edges in batches of
$\lfloor s/(500h_0)\rfloor$. The pieces have lengths between
$s/1000$ and $s/100$, except possibly the shorter last piece of
each polygon. Every piece meeting an $s$-ball lies in the concentric
$2s$-ball, where each incident polygon has arclength $O(s)$ by
its projection speed. Split again at all designated attachments,
charging each split to its incident connector. Thus only boundedly
many pieces meet an $s$-ball.

\paragraph{Sampling.}
Mark the vertices and attachments in path order. Consecutive marks
are at most $2h_0$ apart in arclength. For a body $K$ a mark $p$
is eligible if it is inside $K$ at depth at least $\rho/100$ and
some facet $F$ of $K$ in the given sector has
$|l_F(p)|\le3s$, $D_F(p)\ge Ls$. Sample first and last eligible
marks per piece per body. For $r=s/2,s,2s,\ldots$ up to the cube
diameter also use grid nodes of spacing $r/(32d)$ in $Q$ at depth
in $[r/2,3r]$. These cover $r\le\delta<2r$ within $r/8$ by rounding to the
nearest grid node. The depth changes by at most the rounding
distance. Packing in the boundary strips costs $O_d(qr^{1-d})$
nodes per scale. The eligible marks of each body lie within $3s$
of its boundary, so their pieces meet a strip covered by
$O_d(s^{1-d})$ balls of radius $s$. Summing gives $O_d(qs^{1-d})$
sites in all.

At a retained $x$ of depth $\delta<s/2$ use its facet $F$ and
write $H=(p-x)\cdot u_F$. In the $s$-ball about $x$, every mark
of its sector with $|H|\le\delta/8$ is eligible and has a
transverse $s$-disk in the open body. Indeed the cylinder there
leaves depth $\delta/8$, and the foot on $F$ has clearance at
least $Ms(\sqrt M-1)-s>Ls$.

For a graph point $p$ in this ball we have
$\alpha(p)\lesssim (|H|+\delta)/(Ms)$ by the modified depth test.
The disk comparison gives \eqref{eq:flow13} for this sector,
including connector edges. In particular $\alpha(p)<a/10$, so
the path can continue towards $H=0$ at every junction. Starting
within $s/25$ with $|H|\ge\delta/16$, follow it to the first
mark at or after $|H|=\delta/16$. The overshoot is at most
$2h_0\ll\rho\le\delta$, so $|H|\ge\delta/32$ throughout and the
mark is eligible. Along this motion \eqref{eq:flow14} decreases
the squared distance at rate at least $2c\delta$ per unit arclength,
keeping the path in the ball. From smaller initial offsets an
adjacent mark suffices. Starting from a covering point within
$s/100$ yields an eligible mark within $s/100+2h_0$. The first
or last eligible mark on its piece therefore supplies a site within
$s/40$ of $x$.

Any wrong site $p$ within $s/25$ must be a graph sample, since
the interior grid has depth at least $s/4$. Its witnessing trimmed
foot is within $3s$ of $p$ and that of $x$ is within $s/2$ of $x$.
Thus both sectors agree since $x\notin\mathcal E$. Now $p$ is
outside $K$, so $|H|>\delta/8$. Descend to the eligible mark $z$
just constructed. Take the incoming piece at $z$ and its first
eligible mark in the direction of travel. This mark was sampled.
It lies on the descent if the piece was entered at an endpoint.
Otherwise the descent began partway along this piece at $p$.
If an eligible mark preceded $p$, the ray from that mark through
$p$ would meet the transverse disk at $z$. Indeed the whole piece
projects on $u_F$ with absolute speed above $.99$, so the ray
reaches the plane of this disk within $2s/100$ of the earlier
mark. Convexity would put $p$ inside $K$. Only $z$ needs the disk.

The sampled mark thus lies on the descent, at arclength at least
$\rho/100$ from $p$ by the depth of $p$ in its own body. Integrating
\eqref{eq:flow14} gives a squared advantage of at least
$2c\delta\rho/100\ge c\rho^2/50$. Division by the sum of the
distances gives a gap $\gtrsim\rho^2/s$. For a farther wrong
site compare $s/25$ with $s/40$. For $\delta\ge s/2$ we have
$D_-\ge\delta$ and $D_+\le\delta/8$. Both comparisons suffice
since $4\rho\le s$.

\paragraph{Certification and bit cost.}
Take $\mu=\lambda_0\rho^2/s$ with $\lambda_0>0$ rational and
small enough that the gap exceeds $4d\mu$. Choosing
$c_2<\lambda_0$ gives $\mu>\gamma$ for $\gamma>0$, and always
$\mu\gtrsim t^3$. Round to a dyadic mesh of order $t^3$ so fine
that each site moves less than both $\rho/200$ and $\mu/2$.
This keeps the true labels and a gap above $2d\mu$. At zero margin
use a mesh of order $t^4$ with small coefficient for the extra
guarantee. Squared distances on $Q$ change by at most a dimensional
constant times the movement, so the squared gap remains at least
a fixed positive rational multiple of $\rho^2\asymp w^2$.
Merge duplicate sites. For each body and site $P$ of its label
intersect the body and $P$'s closed Voronoi cell with the tests
\[
        |x-U|^2-|x-P|^2\ge 2d\mu\|x-P\|_\infty+\mu^2
\]
for every wrong $U$. These are $2d$ affine inequalities per $U$.
For $r=|x-P|$ we have $r\le d\|x-P\|_\infty$, so each test gives
$|x-U|^2\ge(r+\mu)^2$. Conversely a gap greater than $2d\mu$
implies all these tests by expansion. Include the corresponding affine squared-gap test when
requested. The pieces have disjoint interiors. Sum their rational
volumes by vertex enumeration and recursive coning of facets to
the mean of the vertices, ignoring lower dimensional pieces.
Some assignment certifies volume at least $1-\epsilon$.

In fixed dimension the lattice has $O_d(h_0^{-d})$ points
and each path uses $O_d(h_0^{-1})$ steps. As $h_0\asymp s^4$
and $s\gtrsim\epsilon/q$, the number of shifts, steps, pairwise
segment tests and mark tests is polynomial in the input length
and $1/\epsilon$. The direction and clock increments use fixed
dyadic grids. Their partial sums need only logarithmically many
extra bits in the number of steps. A rational attachment is found
by a single linear equation on a main edge and never changes later
edges. The backward projections are rounded at each step. Thus
each new field evaluation has rational inputs of polynomial bit
length. Finally, vertex enumeration solves fixed-size systems and
the coning recursion has depth at most $d$. At each stage even an
unreduced sum of polynomially many rational terms of polynomial
bit length has polynomial bit length.

The constants and the degree of the polynomial are not explicit.
To find suitable constants, enumerate
rational tuples with integer bounds on count and mesh factors,
gap constants and a work exponent $k$. For input bit length $B'$
stop each trial after $(2+B'+\lceil1/\epsilon\rceil)^k$ bit
operations, including verification in this cap. Reject malformed or
incomplete trials. Given the proposed output and an integer bound
$J\ge1$ in the tuple, check true membership, at most
$Jq(\Delta/w^2)^{d-1}$ sites and membership in one grid
$2^{-j}\mathbb Z^d$ of spacing in
$[t^3/J,Jt^3]$. Require certified volume at least $1-\epsilon$
with $\mu>\gamma$ and $\mu\ge t^3/J$. For the finer grid replace
$t^3$ by $t^4$ in the spacing test and impose squared gap
$w^2/J$ on the same volume. The spacing test controls the
denominator $2^j$ and hence the bit bound since the sites lie in $Q$. The construction
above gives a fixed tuple and exponent succeeding throughout the
promised range for each $d$. The first successful index, and hence
all constants used before stopping, are bounded in terms of $d$
alone.
\end{proof}


\begin{thebibliography}{99}
\bibitem{Aur}
F. Aurenhammer,
\href{https://doi.org/10.1137/0216006}{Power diagrams: properties, algorithms and applications},
\emph{SIAM J. Comput.} \textbf{16} (1987), 78--96.
\bibitem{B}
C. J. Bishop, \href{https://doi.org/10.1007/s00454-016-9772-8}{Nonobtuse triangulations of PSLGs},
\emph{Discrete Comput. Geom.} \textbf{56} (2016), 43--92.
\bibitem{LVQ}
K. Crammer, R. Gilad-Bachrach, A. Navot and N. Tishby,
\href{https://proceedings.neurips.cc/paper/2002/file/bbaa9d6a1445eac881750bea6053f564-Paper.pdf}{Margin analysis of the LVQ algorithm},
\emph{Advances in Neural Information Processing Systems} \textbf{15} (2002).
\bibitem{Dudley}
R. M. Dudley, \href{https://doi.org/10.1016/0021-9045(74)90120-8}{Metric entropy of some classes of sets with differentiable boundaries},
\emph{J. Approx. Theory} \textbf{10} (1974), 227--236.
\bibitem{FM}
A. Flores-Velazco and D. M. Mount,
\href{https://doi.org/10.4230/LIPIcs.ESA.2021.44}{Boundary-sensitive approach for approximate nearest-neighbor classification},
in \emph{29th Annual European Symposium on Algorithms}, LIPIcs
\textbf{204} (2021), 44:1--44:15.
\bibitem{HR}
M. Heveling and M. Reitzner,
\href{https://doi.org/10.1214/08-AAP561}{Poisson--Voronoi approximation},
\emph{Ann. Appl. Probab.} \textbf{19} (2009), 719--736.
\bibitem{Comp}
M. Liu, Conforming Delaunay meshes and the cost of removing
Voronoi weights, companion manuscript.
\bibitem{Teacher}
S. Salzberg, A. Delcher, D. Heath and S. Kasif,
\href{https://ijcai.org/proceedings/1991/103}{Learning with a helpful teacher},
in \emph{Proc. IJCAI}, 1991, 705--711.
\bibitem{Salz}
S. Salzberg, A. Delcher, D. Heath and S. Kasif,
\href{https://doi.org/10.1109/34.387506}{Best-case results for nearest-neighbor learning},
\emph{IEEE Trans. Pattern Anal. Mach. Intell.} \textbf{17} (1995), 599--608.
\end{thebibliography}
\end{document}